\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=red,
  urlcolor=purple,filecolor=purple]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\OO}{\mathcal O}
\newcommand{\XX}{\mathcal X}
\newcommand{\RR}{\mathcal R}
\newcommand{\NN}{\mathcal N}
\newcommand{\KK}{\mathcal K}
\newcommand{\LL}{\mathcal L}
\newcommand{\HH}{\mathcal H}
\newcommand{\PP}{\mathbb P}

\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\lgd}{\log_2}
\newcommand{\pos}[1]{(#1)_+}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\DeclareMathOperator{\diam}{diam}
\allowdisplaybreaks
\hypersetup{pdftitle={Critical Weights and the 2-Adic Dimension of Collatz Records},
  pdfauthor={Yakun Wang},
  pdfkeywords={Collatz map, inverse histories, intercept records, critical exponents,
  Hausdorff measure, 2-adic integers}}
\title{\Large\bfseries\MakeUppercase{Critical Weights and the 2-Adic}\\
  \MakeUppercase{Dimension of Collatz Records}}
\author{Yakun Wang\\[-2pt]\small\href{mailto:yakunw19@gmail.com}{\texttt{yakunw19@gmail.com}}}
\date{\small 28 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For each positive odd endpoint we maximize the affine intercept
over Collatz histories with at most $n$ odd steps. A strict
improvement selects a record word of length $n$. Let $P$ consist
of the least positive odd starts of all record words, including
labels that later disappear. Let $\KK$ consist of the odd $2$-adic
integers with an infinite gap sequence in which every nonempty
prefix is a record. With $\theta$ the binary entropy of $\log_3 2$,
we prove
\[
 \#(P\cap[1,Y])\asymp Y^\theta(\log Y)^{-3/2},\qquad
 \sum_{x\in P}x^{-\theta}<\infty,\qquad
 \dim_H\KK=\theta,\qquad \HH^\theta(\KK)=0.
\]
A record with $S$ divisions by two receives weight $2^{-sS}$.
We determine the order of the partition sum $Z_n(s)$ for each
fixed $s$ from just below $\theta$ to infinity. At $\theta$ it has
order $(n+1)^{-3/2}$. The transition occurs at
$s_c=-\lgd(1-\log_3 2)$. Summing $x^{-s}$ or $\mu_n(x)^s$ over
new labels $x$ at depth $n$ gives the same order as $Z_n(s)$,
where $\mu_n(x)$ is the score of $x$.
At $s=1$ a comparison with losses on old labels gives eventual
strict decrease of the total score.

On a subset of $\KK$ of dimension $\theta$, all prefix advantages
have a common positive lower bound and the logarithmic gain $X_n$
is eventually positive with $X_n=n^{1/2+o(1)}$. We determine the
dimension of every nonnegative level of $\lim_{n\to\infty} X_n/n$. The least
possible rate $\log3-\tfrac94\log2$ is attained by $15/431$.
Even the set where the lower limit equals this rate has dimension
zero.

Lean~4 proofs cover all 33 numbered mathematical results.
The existence of a finite table satisfying two explicit
families of integer inequalities is taken as an input where
needed. A witness is verified outside Lean by exact integer
arithmetic. Only the proof of eventual strict decrease of
the total score also requires two external Diophantine
theorems.%
\footnote{See \texttt{record-laws} in
\url{https://github.com/wyakun/collatz-papers}.}

\end{abstract}

\section{Which starts appear, and which paths persist?}\label{sec:results}

An odd integer can win a comparison of inverse histories at one
depth and lose it at the next. We ask how many integers ever
appear as the least starts of winning histories. We also ask how
large a set of infinite paths can win every comparison. The two
questions lead to the same exponent but require different lower
bounds.

The author's interest in retaining the arithmetic history of an
integer was inspired by the constructions of the hyperreal and
surreal numbers. In the Collatz problem, histories with the same
endpoint and the same number of odd steps can have different
energies \cite{component}. Here we follow the starts of the
maximizing histories as the allowed number of odd steps increases.

\subsection{The table and its labels}

Write $\OO$ for the positive odd integers. We use the maps
\[
 T x=\begin{cases}x/2&x\text{ even},\\(3x+1)/2&x\text{ odd},\end{cases}
 \qquad Ux=(3x+1)2^{-a(x)},\quad a(x)=v_2(3x+1)\quad(x\in\OO).
\]
For $A=(a_1,\ldots,a_n)$ with $a_j\ge1$ put $S_j=\sum_{i\le j}a_i$,
$S_0=0$ and $S=S_n$. A realization of $A$ starts at $x\in\OO$
with $a(U^{j-1}x)=a_j$ for $1\le j\le n$. Its endpoint is
\begin{equation}\label{eq:affine}
 y=U^nx=T^Sx=G(A)x+h(A),\qquad
 G(A)=3^n2^{-S},\quad h(A)=2^{-S}\sum_{i=0}^{n-1}3^{n-1-i}2^{S_i}.
\end{equation}
The empty word has intercept zero. Denote by $H_n(y)$ the
greatest intercept among histories reaching $y$ in at most $n$
odd steps. Following \cite{digits}, call a word of length $n\ge1$
an \emph{intercept record} if
\[
                  h(A)=H_n(y)>H_{n-1}(y).
\]
Its advantage is $g(A)=(h(A)-H_{n-1}(y))/G(A)$. Give other words
advantage zero. Write $\RR_n$ for the set of records. These
definitions are independent of the realization. Section~\ref{sec:labels}
recalls the finite recursion and proves the comparisons we need.

Let $x(A)$ be the least positive realization of $A$. We use
\[
 \XX_n=\{x(A):A\in\RR_n\},\quad \XX_0=\varnothing,\quad
 \NN_n=\XX_n\setminus\XX_{n-1},\quad P=\bigcup_{n\ge1}\XX_n.
\]
For $x=x(A)\in\XX_n$ the score at depth $n$ is
$\mu_n(x)=\log(1+g(A)/x)$. It is zero elsewhere. Put
$b(x)=\sup_{n\ge1}\mu_n(x)$. Each label in $P$ first appears
at a unique depth and attains its largest score then.
The union includes all labels that subsequently disappear.

For a record $A$ let $y$ be the endpoint reached from $x=x(A)$.
The score is the increase in the maximum energy at $y$ in the
sense of \cite{component}. Indeed, $y-H_n(y)=G(A)x$, so
\[
 \mu_n(x)=\log\frac{y}{y-H_n(y)}
          -\log\frac{y}{y-H_{n-1}(y)} .
\]
For example, $3$ is the least start of the record $(1)$.
After two odd steps both $3$ and $1$ reach $1$, with words
$(1,4)$ and $(2,2)$ and intercepts $5/32$ and $7/16$,
respectively. Thus $3$ drops out at depth two.

All logarithms without a subscript are natural. Set
\[
 \pi=\log_3 2,\quad \rho=1/\pi,\quad \gamma=1-\pi,\quad
 \theta=-\pi\lgd\pi-\gamma\lgd\gamma,\quad u_n=(n+1)^{-3/2}.
\]
In particular $\theta=0.949955527\ldots$. Comparisons denoted by
$\asymp$ are two-sided up to positive constants for all sufficiently
large values of the indicated variable.

\begin{theorem}[All labels]\label{thm:labels}
As $Y\to\infty$ through real values,
\[
 \#\{x:b(x)\ge Y^{-1}\}\asymp \#(P\cap[1,Y])
                  \asymp Y^\theta(\log Y)^{-3/2}.
\]
For $s>0$ each of $\sum_{x\in P}x^{-s}$ and $\sum_x b(x)^s$
converges exactly for $s\ge\theta$. At equality,
\[
 \sum_{\substack{x\in P\\x>Y}}x^{-\theta}
       \asymp \sum_{x>Y} b(x)^\theta \asymp (\log Y)^{-1/2}.
\]
\end{theorem}

\subsection{Infinite paths}

Write a gap $a$ as a one followed by $a-1$ zeros. The resulting
bits give the parities of the inputs to $T$ up to time $S-1$.
At time $S$ there is another one. Thus a word of duration $S$
prescribes $S+1$ bits, the last of which begins the next gap.
The nested congruences for an infinite gap sequence determine a
unique odd $2$-adic integer. Let $\KK$ be the set obtained when
every nonempty prefix is a record. In the example above,
$3\in P$ but $3\notin\KK$. Its first gap nevertheless extends
to the infinite record path of $-1\in\Z_2$, whose gaps are all
one (Proposition~\ref{prop:levels}). We work in $\Z_2$ with
the metric $|x-y|_2$. Put
\[
                  X_n=n\log3-S_n\log2 .
\]
For $c>0$ let $\KK_c^+$ consist of those paths in $\KK$ for
which every advantage is at least $c$ and
\begin{equation}\label{eq:gain}
                 X_n=n^{1/2+o(1)}>0\quad\text{eventually}.
\end{equation}

\begin{theorem}[Infinite records]\label{thm:paths}
We have $\dim_H\KK=\theta$ and $\HH^\theta(\KK)=0$.
For some $c>0$ the same two conclusions hold for $\KK_c^+$.
Moreover $\KK\cap\OO$ consists precisely of the positive odd
integers that set records at every depth. Any positive integer
in $\KK_c^+$ would satisfy $U^nx\to\infty$.
\end{theorem}

Every finite prefix has an ordinary integer realization. There
need be no single positive integer realizing all of them.
The construction of $\KK_c^+$ gives zero mass to every countable
set. It leaves the existence of a positive integer in that set
open. Proposition~\ref{prop:ordinary} gives an exact escape test
using a larger set of the same dimension.
Section~\ref{sec:gauges} gives finer measure statements for
$\KK$ and $\KK_c^+$. Proposition~\ref{prop:levels} determines the dimension
for each nonnegative limiting value of $X_n/n$, including the
case of a fixed positive margin chosen for that value.

\subsection{Two exponents}

Let $\RR_n(c)=\{A\in\RR_n:g(A)\ge c\}$, including the strict
record test when $c=0$. Put
\[
 Z_n(s,c)=\sum_{A\in\RR_n(c)}2^{-sS(A)},\quad Z_n(s)=Z_n(s,0),
 \qquad p=\log_3(\pi/\gamma),\quad s_c=-\lgd\gamma=\theta+p.
\]
Here $p=0.488077132\ldots$ and $s_c=1.438032659\ldots$.

\begin{theorem}[Weighted records]\label{thm:partition}
There exists $0<\eps_0<\theta$ such that for each fixed
$s\ge\theta-\eps_0$ there is a $c_s>0$ with
\begin{align*}
 Z_n(s,c_s)&\asymp_s Z_n(s)
 \asymp_s \sum_{x\in\NN_n}x^{-s}
 \asymp_s \sum_{x\in\NN_n}\mu_n(x)^s\\
 &\asymp_s
 \begin{cases}
  3^{(\theta-s)n}u_n &s<s_c,\\
  (2^{s_c}-1)^{-n}(n+1)^{-1/2} &s=s_c,\\
  (2^s-1)^{-n} &s>s_c .
 \end{cases}
\end{align*}
For $s>s_c$ the sequence $(2^s-1)^n Z_n(s)$ converges to a
strictly positive limit.
\end{theorem}

The sum over all depths converges at the entropy exponent. The
second exponent marks a change in the distribution of durations.
To see its origin, assign independent gaps the law
$\PP_q(a=j)=q(1-q)^{j-1}$, $j\ge1$, for $0<q<1$.
Write $R_n(c)$ for the event that the first $n$ gaps belong to
$\RR_n(c)$, and $R_n=R_n(0)$. For $q=1-2^{-s}$,
\begin{equation}\label{eq:q}
                  \PP_q(R_n(c))=(2^s-1)^nZ_n(s,c).
\end{equation}
The value $s_c$ corresponds to $q=\pi$ and zero mean log gain.

\begin{theorem}[Survival]\label{thm:survival}
For $q<\pi$ there is $\eta_q>0$ with
$\PP_q(R_n)\ll_q e^{-\eta_q n}$.
For some $c>0$,
\[
          \PP_\pi(R_n(c))\asymp\PP_\pi(R_n)\asymp(n+1)^{-1/2}.
\]
For every $q>\pi$ there is $c_q>0$ with
$\PP_q(\bigcap_{n\ge1}R_n(c_q))>0$.
\end{theorem}

At the other extreme the gain can decay exponentially.
Here the extremal rate is attained by a rational point.

\begin{theorem}[The lowest gain rate]\label{thm:slow}
Put $v_-=\log3-\tfrac94\log2<0$. On every path in $\KK$
we have $X_n>nv_-$ for $n\ge1$. The point $15/431\in\Z_2$
belongs to $\KK$ and has gaps
\[
           2,\ (2,1,2,4),\ (2,1,2,4),\ \ldots .
\]
Its advantages are at least $5/27$, with equality at every
depth $n\ge5$, and $X_n/n\to v_-$. In particular, a path with
$X_n\le-bn$ infinitely often exists exactly when $b<-v_-$.
Moreover
\[
         \dim_H\{x\in\KK:\liminf_{n\to\infty} X_n/n=v_-\}=0.
\]
\end{theorem}

\subsection{Relation to earlier work and proof outline}

The record count in the fixed band $|S-\rho n|\le D$ from
\cite[Theorem~1.2]{digits} gives our lower bounds to the left of
$s_c$. We adapt the comparisons with shorter histories in
\cite[Section~4]{digits} to obtain lower bounds at and above $s_c$
by allowing the number of ones to vary at a common bit time.
For all-prefix inverse minimality, \cite[Theorem~1]{ballot}
gives the exponential rate
$(\rho-1)[2(\rho-1)/\rho]^{-\rho}=3^{\theta-1}$.
This is also our rate at $s=1$. The families differ even at the
first step. Inverse minimality there requires every forward prefix
to expand, whereas the record $(2)$ has gain $3/4$.

The table interpretation and the limiting masses appear in
\cite{component}. We extend the comparison of new scores
to arbitrary positive powers and to a fixed lower bound on
advantage. Controlling those scores at $s=1$ allows us to remove
the correction for future arrivals in \cite[Theorem~3.4]{component}
at all sufficiently large depths.
All probability statements here concern words.
No randomness is assumed along the orbit of a given integer.

Two exponents enter for different reasons. At $s_c$ the associated
walk has zero drift. Sections~\ref{sec:weak} and~\ref{sec:lower}
give Theorem~\ref{thm:survival} and the orders in
Theorem~\ref{thm:partition} on $[s_c-\delta,\infty)$ for some
$\delta>0$. Together with the measure constructed in
Section~\ref{sec:limit}, these estimates give the dimension and
critical measure of $\KK_c^+$ and the nonnegative gain spectrum
in Section~\ref{sec:gauges}, without the large integer table.
Corollary~\ref{cor:subunit} already gives
$\dim_H\KK<s_c/(1+p)<29/30$. The paths with $\limsup X_n/n\ge0$
have dimension exactly $\theta$ by Proposition~\ref{prop:gain}.

To count all labels we need estimates on both sides of $\theta$.
For labels up to $3^N$ appearing first at depth $n$, the better
of the bounds at $s=\theta\pm d$ supplies the factor
$3^{-d|N-n|}$ in \eqref{eq:arrival}. The integer comparisons of
Section~\ref{sec:grid} establish Lemma~\ref{lem:barrier}.
The resulting moment estimate in Section~\ref{sec:sharp}
extends the partition bounds to just below $\theta$. At $\theta$
the same estimate controls covers of the entire tree, including
paths with large negative logarithmic gain.

At $s=1$ we compare the total score of new labels, over all
durations, with the loss on old labels. Only the loss estimate
in Corollary~\ref{cor:loss} uses the two Diophantine theorems.
The lowest gain rate in Theorem~\ref{thm:slow} has a separate
proof in Section~\ref{sec:slow} starting from Lemma~\ref{lem:clock}.

\section{A comparison at the same depth}\label{sec:labels}

We give the finite arguments to specify exactly which objects
the sums count. For the underlying code and recursion see also
\cite[Lemmas 2.1, 2.2 and 2.4]{digits}.

\begin{lemma}[Coding and inheritance]\label{lem:finite}
Every word $A$ of length $n\ge1$ and duration $S$ has one class
of starts modulo $2^{S+1}$ and one class of odd endpoints modulo
$3^n$. Its least start gives the least positive odd endpoint in
the latter class. Record status and advantage are constant on the
class of starts. At most one record at depth $n$ uses each
endpoint class. Every nonempty prefix of a record is a record,
and
\[
               0\le g(Aa)\le g(A)\le 1/3 .
\]
Every record satisfies $n\le S<3n$.
\end{lemma}

\begin{proof}
Write $C(A)=2^Sh(A)$. The identity $2^Sy=3^nx+C(A)$ gives
\[
 x\equiv(2^S-C(A))3^{-n}\pmod {2^{S+1}},\qquad
 y\equiv 2^{-S}C(A)\pmod {3^n}.
\]
A positive start in the first class gives a positive odd $y$.
Conversely, from any positive odd $y$ in the second class we can
invert the last step. The number $(2^{a_n}y-1)/3$ is a positive
odd integer in the class of the preceding endpoint. Induction
gives a realization with all exponents exact. The map between
these classes is increasing.

With $H_0=0$ the recursion for $H_n$ is
\begin{equation}\label{eq:bell}
 H_n(y)=\max\left(\{0\}\cup\left\{
 \frac{1+3H_{n-1}((2^a y-1)/3)}{2^a}:
 1\le a\le n+2,\quad 2^ay\equiv1\bmod3\right\}\right).
\end{equation}
Indeed $H_k\le (3/2)^k-1$ by induction. If $3\nmid y$, a last
exponent one or two ensures $H_n(y)\ge1/4$, while $a\ge n+3$
gives less than $1/4$. For $3\mid y$ there is no predecessor.
This proves attainment and shows that $H_n$ is constant on
odd inputs congruent modulo $3^n$. We write $H_n(r)$ for the
common value on such inputs in the residue class $r$. At the same endpoint two length $n$ histories of the
same intercept have identical $2^{-S}x$. Oddness identifies $S$
and $x$, hence the word.

A competing history to an intermediate odd endpoint can be
extended by the remaining steps. Its intercept difference is
multiplied by the gain of the extension. This gives inheritance
and monotonicity of the normalized advantage. Deleting the first
step gives a shorter history whose intercept difference from the
original is exactly $G(A)/3$. Finally a record has
$h_j=h(a_1,\ldots,a_j)\ge1/4$ for every $j\ge1$.
Thus $h_1=2^{-a_1}$ and $h_j\le7h_{j-1}2^{-a_j}$ for $j>1$.
It follows that $2^S\le4\cdot7^{n-1}<8^n$.
\end{proof}

For a given odd integer $x$, the test for being the least
representative of its first $n$ gaps is $x<2^{S_n(x)+1}$.
Once true, this stays true. The record test can only be lost.
Consequently the depths at which $x\in\XX_n$ form an interval,
possibly empty or infinite. While present, its score never
increases. This proves the assertion about $b$ and shows that
the sets $\NN_n$ are disjoint.

We recall the pairing and sparsity arguments from
\cite[Lemmas 2.5 and 3.1]{component}. They let us extend the
first-power comparison of \cite[Proposition 3.2]{component}.

\begin{lemma}[Children of a record]\label{lem:children}
Fix a record $A$ of positive length. The advantages satisfy
\[
              g(A1)=g(A2)\ge g(A3)=g(A4)\ge\cdots .
\]
At most one child has the old label $x(A)$. Write the other
record labels as $x(A)+2^{S(A)+1}j$ with $j>0$. In increasing
order the lift numbers satisfy $j_k>2^{k-2}$ for $k\ge2$.
\end{lemma}

\begin{proof}
Take a realization of $Aa$ with intermediate endpoint $y$ after
$A$. At the final endpoint a nonempty rival must have last
exponent $a+2i\ge1$. Its preceding endpoint is
$z_i=4^i(y+1/3)-1/3$. For each allowed $i$ its residue modulo
$3^n$, $n=|A|$, is fixed by $A$, since $(4^i-1)/3$ is dyadic.
For rivals with at most $k$ preceding steps the smallest
normalized difference is
\[
 \frac{h(A)+1/3-4^{-i}(H_k(z_i)+1/3)}{G(A)}.
\]
Use $k=n$ to test maximality and $k=n-1$ to compare with shorter
histories. The empty rival is dominated by a one-step history.
The allowed integers $i$ are unchanged within a pair and increase
as a set from one pair to the next. This proves the ordering,
including failures of the record test.

By the congruence in Lemma~\ref{lem:finite}, the least realization
of a child has the indicated form with $j\ge0$. A label remains
old precisely when $j=0$, since the prefix of a given start is
unique. For $Y=U^nx(A)$ the actual last exponent satisfies
\[
               v_2((3Y+1)/2+3^{n+1}j)=a-1 .
\]
Distinct children have distinct valuations and distinct $j$.
Among any $k\ge2$ positive lift numbers at least two have valuations
at least $k-2$. Their difference is divisible by $2^{k-2}$.
Apply this to the first $k$.
\end{proof}

\begin{proposition}[New labels]\label{prop:compare}
For $s,c>0$, $\beta=2^{-s}$ and $n\ge2$,
\begin{equation}\label{eq:compare}
 \frac{(c/2)^s\beta}{1+\beta}Z_n(s,c)
 \le\sum_{x\in\NN_n}\mu_n(x)^s
 \le\sum_{x\in\NN_n}x^{-s}
 \le \left(1+\frac1{1-\beta}\right)Z_n(s).
\end{equation}
\end{proposition}

\begin{proof}
Group the words by parent. Within a pair of children of
advantage at least $c$, at least one is new, giving at least
$\beta/(1+\beta)$ of the weight of the pair. Its score satisfies
\[
 \log(1+g/x)\ge \frac{g}{x+g}\ge c\,2^{-S-1},
\]
where $S$ is the child's duration, $x\le2^{S+1}-1$ and
$g\le1/3$. The other direction uses $\mu_n(x)\le1/(3x)$.
For a parent of duration $S'$ the sum of $j^{-s}$ over positive
lifts is at most $1+\sum_{i\ge0}\beta^i$ by
Lemma~\ref{lem:children}. Multiply this by $\beta^{S'+1}$.
Whenever the parent contributes, its child of last exponent one
is a record and has exactly this latter weight in $Z_n(s)$.
Summing gives the upper bound at depth $n$ itself.
\end{proof}

At the first depth the two words $(1)$ and $(2)$ have least
starts $3$ and $1$, respectively. Both have advantage $1/3$.
The restriction $n\ge2$ in \eqref{eq:compare} matters. For
large $s$ the contribution of the start $1$ exceeds the proposed
upper bound at depth one.

\subsection{A sharp bound on the duration}

Three local comparisons improve the last bound of
Lemma~\ref{lem:finite}. They will give an exact denominator for
the finite calculation and a lower bound on every gain rate.

\begin{lemma}[Duration]\label{lem:clock}
If $A$ is a record of length $n$, then
\[
    4S_j<9j\qquad(1\le j\le n).
\]
\end{lemma}

\begin{proof}
Let $y_j$ be the $j$th odd endpoint and $h_j$ its intercept.
Put $\ell_j=\floor{(9j-1)/4}$ for $j\ge1$, $\ell_0=0$, and set
\[
 e_j=\ell_j-S_j,\qquad c_j=2^{-e_j}h_j .
\]
We prove $e_j\ge0$ with the following strict upper bounds
on $c_j$, in order of $j\bmod4$.
\[
 \begin{array}{c|cccc}
 j\bmod4&1&2&3&0\\\hline
 \text{upper bound}&2/5&1/2&5/8&23/32
 \end{array}
\]
We also keep the following refinements.
\begin{align*}
 j\equiv1\bmod4,\quad
 \big(e_j=0\ \text{or}\ (e_j=2,\ y_j\not\equiv2\bmod3)\big)
                          &\implies c_j<1/3,\\
 j\not\equiv0\bmod4,\ e_j=1,\ y_j\not\equiv2\bmod3
                        &\implies c_j<1/2 .
\end{align*}
At $j=1$ we have $S_1\le2$ and $c_1=1/4$.

Write $c,e,y$ at time $j$, use primes at $j+1$, put $a=a_{j+1}$
and $\Delta=\ell_{j+1}-\ell_j$. Then
\[
          2^\Delta c'=3c+2^{-e},\qquad e'=e+\Delta-a.
\]
Always $h'\ge1/4$. For odd $a$ we have $y'\equiv2\bmod3$,
so $h'\ge1/2$ by using last exponent one. If $a=4$ and
$y\equiv2\bmod3$, the predecessor for exponent two is
$(4y'-1)/3=(y-1)/4$, a unit modulo three. With one further
step available in \eqref{eq:bell} we get $h'\ge7/16$.

First let $\Delta=2$, so $c<5/8$ and $c'<23/32$.
If $e'<0$, the bound $c'\ge2^{-e'}/4$ forces $e'=-1$
and $a=3+e$. For $e=0,2$ the odd exponent gives $c'\ge1$.
For $e\ge3$ we have $4c'<15/8+1/8=2$, also impossible.
If $e=1$ then $a=4$. The case $y\equiv2\bmod3$ gives
$c'\ge7/8$ and in all other cases the second refinement gives
$4c'<3/2+1/2=2$. Thus $e'\ge0$.

If $j\equiv1\bmod4$ the first refinement gives $4c'<2$
when $e=0$, and otherwise $4c'<6/5+1/2<2$. If
$j\equiv2\bmod4$ we have $4c'<3/2+1=5/2$. These are
the remaining bounds in the table. When the second refinement
is required at the new step, $j\equiv1,2\bmod4$, hence
$c<1/2$. Also $e\ge1$, since $e=0$ would give $a=1$
and $y'\equiv2\bmod3$. Thus $4c'<2$.

Finally $\Delta=3$ when $4\mid j$. Here
$8c'<69/32+1$, giving $c'<2/5$ and $e'\ge0$.
If $e'=0$ then $e=0$ would give $a=3$ and $c'\ge1/2$.
If $e'=2$ and $y'\not\equiv2\bmod3$, then $e=0$ would give
$a=1$, also impossible. In both cases $e\ge1$ and
$8c'<69/32+1/2<8/3$, proving the first refinement.
The second follows from $c'<2/5$.
\end{proof}
\section{Survival in bit time}\label{sec:weak}

\subsection{A change of measure}

Use $\mathbf P_q$ and $\mathbf E_q$ for independent bits
$\xi_0,\xi_1,\ldots$ with probability $q$ of a one. Conditioning
on $\xi_0=1$ gives the gap law $\PP_q$. For a word of $m$ bits
put
\[
 N_i=\sum_{j<i}\xi_j,\quad L_i=N_i-\pi i,\quad
 D_m=-\min_{0\le i\le m}L_i,\quad \tau=\log(\pi/\gamma)=p\log3 .
\]
A subscript on $L$ or $D$ always counts bits. A subscript on $X$
counts gaps. At $m=S_n$ we have $X_n=L_m\log3$. Set $h(0)=h\ge0$
and apply the bit updates $h\mapsto h/2$ on a zero and
$h\mapsto(3h+1)/2$ on a one. Then
\begin{equation}\label{eq:flow}
              h(i)=3^{L_i}\left(h+\frac13
                   \sum_{j<i}\xi_j3^{-L_j}\right).
\end{equation}
We write $\mathcal V_m(h)$ for the event $h(i)\ge1/4$ at
$1\le i\le m$. A record of duration $S$ satisfies
$\mathcal V_S(0)$. At the odd returns this follows from
Lemma~\ref{lem:finite}. Between consecutive returns the intercept
decreases after the first bit of the gap.

For a word $w$ of $m$ bits write $[w]$ for its cylinder. Then
\begin{equation}\label{eq:tilt}
 \mathbf P_\pi([w])=2^{-\theta m}e^{\tau L_m},\qquad
 2^{-sS}=3^{(\theta-s)n}\,2^{-\theta S} e^{(s-\theta)X_n}.
\end{equation}
The first equality is valid for every bit string. In particular
the mass of the $S$ bits of a gap word before the final one is
$\pi^n\gamma^{S-n}=\PP_\pi(A)$. To use variable durations inside
one probability space we append the final one. Write $E_n(c)$
for the union of these $S+1$ bit cylinders over $\RR_n(c)$.
They are disjoint since the time of the $(n+1)$st one is unique.
Thus
\begin{equation}\label{eq:coin}
 \mathbf P_q(E_n(c))=q\,\PP_q(R_n(c)),\qquad
 E_{n+1}(c)\subseteq E_n(c)\subseteq\mathcal V_n(0).
\end{equation}
This distinguishes the probability of a specified duration from
the probability of a completed record in an unconditioned bit stream.

\subsection{Bounds used from earlier work}

Write $\sigma^2=\pi\gamma$. For $x,y\ge0$ we use
\begin{gather}
 \sup_j\mathbf P_\pi(N_m=j)\le \frac1{\sigma^2\sqrt{m+1}},\qquad
 \mathbf P_\pi\big(\min_{i\le m}L_i\ge-x\big)
          \ll (1+x)(m+1)^{-1/2},\label{eq:walk}\\
 \mathbf P_\pi\big(\min_{i\le m}L_i\ge-x,\ x+L_m\in[y,y+1)\big)
      \ll (1+x)(1+y)u_m .\label{eq:local}
\end{gather}
These are the Bernoulli estimates in \cite[Lemmas 3.6--3.8]{D}
and \cite[Lemma 3.1]{digits}. The point of the next estimate
is that a lower bound on $h(i)$ still allows a negative $L_i$.
By \cite[Theorem 3.5]{digits} there is $\kappa_0>0$ such that for
$0<\kappa\le\kappa_0$, $h\ge0$ and $y,b\in\R$,
\begin{equation}\label{eq:weak}
 \mathbf P_\pi(\mathcal V_m(h),\ L_m=y,\ D_m\ge b)
       \ll_\kappa (1+h)\exp\{\kappa(y-b)\}u_m .
\end{equation}
The theorem there gives one $\kappa_0$. Its proof works for
every smaller positive exponent, since the sole smallness
condition is $\delta\exp(2\kappa(R+1))<1$ with $\delta<1$ and
$R\ge0$ fixed. All these estimates are independent of the digit
equidistribution theorems.

\begin{proposition}[Continuation]\label{prop:continuation}
For $h,M\ge0$ and $m\ge0$,
\begin{align}
 \mathbf P_\pi(\mathcal V_m(h),\ L_m<-M)
       &\ll (1+h)e^{-\kappa_0 M}u_m,\label{eq:low}\\
 \mathbf P_\pi(\mathcal V_m(h))
       &\ll \frac{1+\log(1+h)}{\sqrt{m+1}}.\label{eq:cont}
\end{align}
In particular $\PP_\pi(R_n)\ll(n+1)^{-1/2}$.
\end{proposition}

\begin{proof}
For $y<-M$ apply \eqref{eq:weak} with $b=M$ and sum over the
unit-spaced terminal values. For the second bound take
$M=\log(1+h)/\kappa_0$. Paths staying above $-M$ are covered by
\eqref{eq:walk}. Otherwise split at any time $j$ of the minimum.
The prefix satisfies the event in \eqref{eq:low} and the suffix
stays relatively nonnegative. Dropping the later intercept tests
bounds the probability by a constant times
\[
             \sum_{j=0}^m u_j(m-j+1)^{-1/2}\ll(m+1)^{-1/2}.
\]
Here and below the bound $\sum_{j=0}^m u_j u_{m-j}\ll u_m$
follows by splitting at $m/2$. The displayed bound follows
by multiplying this one by $m+1$. Use \eqref{eq:coin} to conclude.
\end{proof}

\begin{proposition}[Negative drift]\label{prop:negative}
For $0<q<\pi$, $\mathbf P_q(\mathcal V_m(0))\ll_q e^{-\eta_q m}$
for some $\eta_q>0$.
\end{proposition}

\begin{proof}
Let $M_q(t)=q e^{\gamma t}+(1-q)e^{-\pi t}$.
Since $M'_q(0)=q-\pi<0$, choose $0<d<1$ with
$v=M_q(d\log3)<1$. Subadditivity gives
$\mathbf E_q h(1)^d\le v h^d+1$, and for every $j\ge1$,
\[
           \mathbf E_q h(j)^d\le v h^d+B,\qquad B=(1-v)^{-1}.
\]
On $h^d\le 2(B+1)/(1-v)$, a fixed number $j$ of consecutive
zeros takes the intercept below $1/4$. Fix such a $j$ and put
$w=(1-q)^j$. With $Cw\ge B+1$, $C>1$, use $V(h)=C+h^d$.
On this bounded range
\[
 V(h)-\mathbf E_q[V(h(j))\one_{\mathcal V_j(h)}]
       \ge Cw-B+(1-v)h^d\ge 1+(1-v)h^d .
\]
On the complementary range the difference is at least
$(1-v)h^d-B\ge1+(1-v)h^d/2$. In both cases it is at least
$\min(1/C,(1-v)/2)V(h)$. Iteration over whole blocks, ignoring
the remaining bits, proves the claim. By \eqref{eq:coin} this
also proves the first assertion of Theorem~\ref{thm:survival}.
\end{proof}

\subsection{Just to the left of the transition}

The positive band estimate \cite[Theorem 1.2]{digits} provides
fixed $D,c_*>0$ such that for all sufficiently large $n$ there
is an $S$ with
\begin{equation}\label{eq:band}
 |S-\rho n|\le D,\qquad
 \#\{A\in\RR_n(c_*):S(A)=S\}\gg 3^{\theta n}u_n .
\end{equation}
Consequently $Z_n(s,c_*)\gg_s3^{(\theta-s)n}u_n$ for every fixed
$s>0$. We first show how far the elementary upper bounds take us.

\begin{proposition}[A left neighbourhood]\label{prop:near}
For some $0<\delta\le p/2$, the orders of
Theorem~\ref{thm:partition} hold on $s_c-\delta\le s<s_c$
without the finite calculation.
\end{proposition}

\begin{proof}
Choose $\delta$ with $2\delta\log 3\le\kappa_0$. For a fixed
$s$ in the stated interval put $k=(s_c-s)\log 3>0$.
For a duration $S$, write $y=n-\pi S$. By \eqref{eq:tilt},
after dividing by $3^{(\theta-s)n}$ the contribution to $Z_n(s)$
is the $\mathbf P_\pi$-mass of the corresponding $S$ bits
times $e^{-ky}$. All these strings satisfy $\mathcal V_S(0)$.
Use \eqref{eq:weak} with $b=0$ and $\kappa=k/2$ for $y\ge0$,
$\kappa=2k$ for $y<0$. The result is $O_s(u_n e^{-k|y|/2})$
since $S\ge n$. The $y$'s are spaced by $\pi$. Now sum, use
\eqref{eq:band}, and apply Proposition~\ref{prop:compare}.
\end{proof}

\begin{corollary}[A dimension bound without the computation]\label{cor:subunit}
There are $\theta<s_0<s_c/(1+p)$ and $d>0$ such that, uniformly
for $s\ge s_0$, $Z_n(s)\ll e^{-dn}$. For every such $s$ both
series in Theorem~\ref{thm:labels} converge and $\HH^s(\KK)=0$.
In particular
\[
               \dim_H\KK<\frac{s_c}{1+p}<\frac{29}{30}.
\]
\end{corollary}

\begin{proof}
Take $s=\theta+t$ in Proposition~\ref{prop:near}, with $0<t<p$.
The function $(\theta+t)/(1+t)$ increases strictly with $t$
since $\theta<1$. Choose
\[
        \frac{s}{1+t}<s_0<\min\left(s,\frac{s_c}{1+p}\right),
           \qquad R=\frac{1+t}{s}\log3 .
\]
For durations with $S\log2\le Rn$, compare weights at $s_0$
and $s$. For the longer durations use the bound of $3^n$ records
from Lemma~\ref{lem:finite}. This gives
\[
 Z_n(s_0)\le e^{(s-s_0)Rn}Z_n(s)+3^ne^{-s_0 Rn}
           \ll e^{(\log3-s_0 R)n},
\]
as $sR=(1+t)\log3$ and $Z_n(s)\ll3^{-tn}u_n$.
The exponent is negative. Increasing the power only decreases
the sum. Use \eqref{eq:compare} and disjointness of first
appearances for the two series. The completed cylinders cover
$\KK$ at depth $n$ with total cost $2^{-s_0}Z_n(s_0)$ and
maximum diameter at most $2^{-n-1}$.

For the rational bound, the estimates for $\pi$ at the start
of Section~\ref{sec:grid} give $p>20/41$ and $s_c<151/105$ by
\[
  \left(\frac{630929752}{369070248}\right)^{41}>3^{20},
  \qquad
  \left(\frac{369070245}{10^9}\right)^{105}2^{151}>1.
\]
These comparisons do not use the table.
\end{proof}

\section{Lower bounds at a common bit time}\label{sec:lower}

The event $R_n$ has a duration that depends on the word.
For both remaining survival bounds we work at the deterministic
time $S=2n$. We can then add the probabilities of many different
counts of ones without assigning the same surviving path a
separate cost for every count.

\subsection{Excluding short competitors}

We adapt the comparison of \cite[Section 4]{digits} to a moving
endpoint and a variable bias. We also allow competitors with an
arbitrary nonnegative integer input and either output parity,
so we give the counting argument for this larger class. For a bit string
$w$ of length $m$ with $k$ ones let $G(w)=3^k2^{-m}$ and let
$h(w)$ be its final intercept starting at zero. Write $C(w)=2^m h(w)$.
For prescribed $m,k$, the integer $C(w)$ determines the string.
Indeed, if the first bit is zero this integer is twice the
numerator of the remaining string. If it is one, there is the
additional odd term $3^{k-1}$. Read the parity and repeat.

Use the parameters
\[
 \alpha=\log3\left(1-\frac{\log2}{\log(5/2)}\right),\quad
 I_l=\{i:l\le i\le S-l\},\qquad Q_l=\sum_{i\in I_l}e^{-\alpha L_i}.
\]
Fix a nonnegative path $A$ of $S$ bits, meaning $L_i\ge0$
throughout, with $N$ ones and terminal level $b=N-\pi S$.
Set $G=3^b$. For $S>0$ this path starts with a one and can be
realized with an odd output by prescribing the next bit. At a cut
$i$ let $z=L_i$, $m=S-i$ and $k=N-N_i$. Say that the cut has a
\emph{rival} if $h(A)\le KG$ and for some realization a string
$D$ of $d$ bits and $k$ ones, starting at a nonnegative integer
and ending at the same output, satisfies
\begin{equation}\label{eq:rival}
                f=G(D)\ge Ge^{-\alpha z},\qquad h(D)\le G/4+f/3 .
\end{equation}
With $K>0$ and integer $l\ge1$ fixed,
call the path \emph{clean} if
\[
           Q_0\le K,\qquad Q_l\le1/4,\qquad
           \text{there is no rival at any }i\in I_l.
\]
By \eqref{eq:flow}, $Q_0\le K$ ensures $h(A)\le KG$.

\begin{lemma}[Cost at a cut]\label{lem:rival}
For a rival put $r=m-d$. Then $r\ge0$, $0\le z\le r$.
For each fixed $r$ the last $m$ bits of $A$ are determined by $D$
and an integer with at most $(2K+5)(5/2)^r$ possible values.
Their $\mathbf P_q$-weight is $(1-q)^r$ times that of $D$.
\end{lemma}

\begin{proof}
The ratio $f/G=2^r3^{-z}$ gives $3^z\le(5/2)^r$, proving the
first assertions. Let $V$ be the last $m$ bits, $x'$ their
initial value and $v$ the input to $D$. Equality of outputs gives
\[
        C(V)=2^r C(D)+3^k\Delta,\qquad \Delta=2^r v-x' .
\]
Since $G(V)=G3^{-z}$, we have
$h(V)/G(V)\le K3^z$ and $2^r h(D)/f\le3^z/4+2^r/3$.
Their difference equals $\Delta$, so $|\Delta|\le(K+2)(5/2)^r$.
The numerator determines $V$, and the weights differ by $r$
zero bits. This argument works also when the cut lies inside a gap.
\end{proof}

\begin{lemma}[A sum over counts]\label{lem:charge}
Fix $q\ge\pi$, $q<1$, and $K,l$ as above. For fixed $S$ let
$\mathcal J$ be any finite set of integers $j\ge n\ge1$ with
$j+l-\pi S\ge l+2$. Let $F_j$ be the clean strings of length $S$
with $j+l$ ones. With $c_r=(12l\,2^r)^{-1}$,
\begin{equation}\label{eq:charge}
 \sum_{j\in\mathcal J}\mathbf P_q(F_j)
 \ll_{q,K,l}
 \sum_{r=0}^{S+4l}(r+1)[2(1-q)]^r\,\PP_q(R_n(c_r)).
\end{equation}
\end{lemma}

\begin{proof}
First fix $j$ and $A\in F_j$. Write $N=j+l$ and take a
realization with odd endpoint $y$. We show that
\begin{equation}\label{eq:sep}
                 H_j(y)\le G/4,\qquad H_N(y)\ge G/3.
\end{equation}
The second inequality follows from the first one bit of $A$.
For any history $B$ of $k\le j$ gaps ending at $y$, induction on
$k$ gives
\[
 h(B)\le(3/2)^l+
       \frac G3\sum_{\substack{i\in I_l\\N_i\ge N-k}} e^{-\alpha L_i}
       \le G/4 ,
\]
since $(3/2)^l\le G/6$. The case $k\le l$ follows from the
elementary bound for $H_k$. For $k>l$ delete the first gap of
$B$, reducing its intercept by $G(B)/3$. The remaining intercept
is at most $G/4$ by induction. The one bit of $A$ with
$N_i=N-k$ immediately before it is in $I_l$, since $N-k\ge l$
and at least $k$ bits remain. If $G(B)\ge Ge^{-\alpha L_i}$,
then $B$ is a rival there. The term at $i$, absent at $k-1$,
therefore covers the deleted contribution.

Some increment between $j$ and $N$ has size at least $G/(12l)$.
Let its winning word have depth $k'$, duration $d$ and gain $f$.
Deleting its first gap gives $f\ge G/(4l)$. As $k'\le N$,
$d\le S+4l$. Its record prefix of $j$ gaps has duration $s\le d$.
Set $r=S+4l-s$. By inheritance and $f/G\le2^{S-s}\le2^r$ the
prefix has advantage at least $c_r$.

Given this prefix, the remaining $d-s\le r$ bits and their length
have at most $(r+1)2^r$ descriptions. They fix the winning word
and thereby $y\bmod 3^j$. This determines $C(A)\bmod3^j$.
Since $0\le C(A)\le K3^N$, at most $\floor{K3^l}+1$ quotients
remain, and $C(A)$ recovers $A$. The ratio of the weight of $A$
to that of its assigned prefix is $q^l(1-q)^{r-5l}$.
This proves the required bound for each $j$ with the last
probability replaced by $\PP_q(R_j(c_r),S_j=S+4l-r)$.

For fixed $r$ the duration in this last event is the same for
every $j$. The events are disjoint as $j$ varies, because the
partial sums of positive gaps increase strictly. They all imply
$R_n(c_r)$. Summing first over $j$ gives \eqref{eq:charge}.
\end{proof}

Suppose that for $S=2n$ the left side of \eqref{eq:charge}
is $\gg f_n$ and $\PP_q(R_n)\ll f_n$. Since $2(1-q)<1$, we can
fix $R$ so the terms with $r>R$, including the implied constant,
cost less than half the lower bound. On $0\le r\le R$ use
$R_n(c_r)\subseteq R_n(c_R)$. We obtain
\begin{equation}\label{eq:truncate}
                        \PP_q(R_n(c_R))\gg f_n .
\end{equation}

\subsection{The central bias}

We recall the uniformity in the clean path bound from
\cite[Section 4, after Lemma 4.2]{digits}. There are fixed $K,l$
such that whenever $b=N-\pi S\ge1$ and
$32|N-(S+1)\pi|\le\sigma^2\sqrt{S+1}$,
\begin{equation}\label{eq:clean}
 \mathbf P_\pi(A\text{ clean},\ N_S=N)\ge b\,u_S/64 .
\end{equation}
For clarity, the binomial lower bound and cyclic starting index
count in \cite[Lemmas 3.6 and 3.9]{D} give at least $b\,u_S/32$
before exclusions. Put $a_l=\sum_{i\ge l}u_i$. On paths with
this endpoint staying nonnegative the unnormalized expectation
of $Q_l$ is $O(b a_l u_S)$. Indeed, split at each $i$ with
$z\in[v,v+1)$, use \eqref{eq:local} on both sides and sum
$(v+2)^2e^{-\alpha v}$ over $v\ge0$ integral. Also
$\sum_{i\in I_l}u_i u_{S-i}\ll a_l u_S$.

At a fixed cut and shortening $r$, the prefix stays nonnegative
and ends in $[0,r]$. The rival $D$ ends at level $b-z+\pi r$
and stays above $-r-1$. Indeed $h(D)\le f3^r$, so every one
bit in it has preceding level at least $-r-1$ by \eqref{eq:flow}.
Use the next one or the endpoint for the intervening zeros.
Applying \eqref{eq:local} to both strings and
Lemma~\ref{lem:rival} to the possible displacements gives total
cost at the cut at most
\[
        O_K(b u_i u_{S-i})
        \sum_{r\ge0}(r+4)^6\big((5/2)\gamma\big)^r .
\]
Here $u_d\le(r+4)^2 u_{S-i}$, and $(5/2)\gamma<1$.
Choose $K$ large to control $Q_0$, then $l$ large to control
$Q_l$ and the sum over interior rivals. This proves
\eqref{eq:clean} with choices independent of $b$.

Take $S=2n$, $d=\floor{\sigma^2\sqrt{S+1}/256}$ and use the $d$
integers
\[
                 \floor{\pi S}+3+d\le j<\floor{\pi S}+3+2d .
\]
For large $n$ they satisfy $j\ge n$ and the hypotheses of
\eqref{eq:clean} with $N=j+l$, $b\ge l+2+d$.
The sum on the left of \eqref{eq:charge} is at least
$d^2u_S/64\gg(n+1)^{-1/2}$. Apply Proposition~\ref{prop:continuation}
and \eqref{eq:truncate} with $f_n=(n+1)^{-1/2}$.
This proves the central assertion of Theorem~\ref{thm:survival}.

\subsection{Positive drift}

Take $q>\pi$ and choose $0<t<\alpha$ so that
\[
               v=M_q(-t)<1,\qquad w=e^t(5/2)(1-q)<1 .
\]
The probability of staying nonnegative for $S\ge1$ bits is at
least $q(1-e^{-t\gamma})$. Force the first bit to be one and
use the bound $1-e^{-tx}$ for the remaining survival probability
from level $x$. The latter bound follows by induction since
$M_q(-t)\le1$ and it is nonpositive for $x<0$.

There is no terminal constraint in the next estimates.
Since $\mathbf E_q e^{-tL_i}=v^i$, the cost on nonnegative paths
of $Q_0>K$ or $Q_l>1/4$ is at most
\[
                 (K^{-1}+4v^l)/(1-v).
\]
For a rival at time $i$ with shortening $r$ we have $L_i\le r$,
a prefix event of probability at most $e^{tr}v^i$.
Sum over all shorter strings of length $S-i-r$, of total mass
one. Independence and Lemma~\ref{lem:rival} bound the mass for
this $i,r$ by $(2K+5)v^i w^r$. This is summable, with total
over $i\ge l$ tending to zero as $l$ increases. Finally
$\mathbf P_q(L_S\le l+2)\le e^{t(l+2)}v^S$.
Choose $K$, then $l$, then $n$ large. At $S=2n$ the clean
paths ending above $l+2$ have mass bounded below by a positive
constant. They have $j=N_S-l\ge n$. Equations
\eqref{eq:charge} and \eqref{eq:truncate} apply with $f_n=1$.
Continuity of probability on decreasing events proves the last
assertion of Theorem~\ref{thm:survival}.

By \eqref{eq:q} and Proposition~\ref{prop:compare} we have proved
Theorem~\ref{thm:partition} for $s\ge s_c$. For $s>s_c$ the
limit in that theorem equals $\PP_{1-2^{-s}}(\bigcap_n R_n)$.
Together with Proposition~\ref{prop:near} this completes the
part of the partition estimate independent of the integer calculation.

\section{A moment at the entropy exponent}\label{sec:sharp}

The small exponent $\kappa$ in \eqref{eq:weak} cannot simply be
replaced by $\tau$. We need to pay for the factor $e^{-\tau L_S}$
at negative endpoints, including the full cost of earlier descents.
We first isolate the local calculation that provides this saving.

\subsection{A necessary test at every bit}

Put $M=3^{13}$ and write $r/2$ for division by two modulo $M$
when $r$ denotes a residue. A state is a residue $r$ and an
intercept $h$. The two successors, for a zero and a one, are
\[
 d_0(r,h)=(r/2,h/2),\qquad
 d_1(r,h)=((3r+1)/2,(3h+1)/2).
\]
Call the state admissible if $3\nmid r$ and $h>H_{13}(r)$.
For an initial state $(r,h)$ let $\mathcal A_m$ be the event that
all states from time $0$ through time $m$ are admissible.
Write $r_i,h(i)$ for the states along the path.

\begin{lemma}[Realized states]\label{lem:real}
For a record of $n\ge14$ gaps take any realization $x$ with duration
$S$. Starting at $(x\bmod M,0)$, the states at every bit time
$30\le i\le S$ are admissible. The lower endpoint $30$ is sharp.
\end{lemma}

\begin{proof}
The residues are $T^ix\bmod M$. The first thirteen gaps have
duration at most $29$ by Lemma~\ref{lem:clock}. At an odd
return in the indicated range the record beats every history of
at most thirteen gaps. Its endpoint is a unit modulo three.
For intervening even values use
$H_{13}(2y)\le2H_{13}(y)$ on residues. Indeed, increasing a
possible last exponent for $2y$ by one gives a term at $y$
with the same predecessor class modulo $3^{12}$ and half the
intercept. This uses
the recursion before discarding large exponents.
The actual intercept at an even input is twice its value at
the next time. Work backwards from the next odd return.

For sharpness take the record $(2)(2,1,2,4)^3(2)$ constructed
in Proposition~\ref{prop:duration} independently of this lemma.
At time $29$ it has just completed its thirteenth gap.
The intercept equals $H_{13}$ at that return, so the strict
test fails.
\end{proof}

\begin{lemma}[One-bit inequality]\label{lem:barrier}
Let $\beta=2^{-\theta}$. There are a function $F\ge0$ on states
of positive height and a constant $C_0>0$ with
$F(r,h)\le C_0 h$ on admissible states, such that for every
$H\ge1$ there exists $\eta_H>0$ satisfying
\begin{equation}\label{eq:drift}
 \beta\big(F(d_0(r,h))+F(d_1(r,h))\big)
        +\eta_H\one_{\{h\le H\}}\le F(r,h)
\end{equation}
at every admissible state.
\end{lemma}

We prove Lemma~\ref{lem:barrier} in Section~\ref{sec:grid}.
The left side includes both children, even those that fail
the test. We need no positive lower bound on $F$ to pass from
this inequality to the moment estimate.

\subsection{The first passage below \texorpdfstring{$-2$}{-2}}

Let $\nu$ be the first $i$ with $L_i<-2$, with $\nu=\infty$
if there is none. Write
\[
 K_j(V)=\mathbf E_\pi\big[
      e^{-\tau L_j}V(r_j,h(j))\one_{\{\nu=j\}\cap\mathcal A_j}\big].
\]
The dependence on the initial state is understood.
All estimates below hold uniformly on admissible initial states.

\begin{lemma}[Contraction at the crossing]\label{lem:contract}
There exist $\Psi$, $C>0$ and $0<\delta<1$ such that
$1\le\Psi(r,h)$ and $h\le\Psi(r,h)\le Ch$ on admissible states,
and
\begin{equation}\label{eq:kernel}
              \sum_{j\ge1}K_j(\Psi)\le\delta\Psi(r,h),
       \qquad K_j(\Psi)\ll u_j\Psi(r,h).
\end{equation}
\end{lemma}

\begin{proof}
Multiplying each one-bit probability by $e^{-\tau(L_{i+1}-L_i)}$
gives $\beta$ by \eqref{eq:tilt}. Thus the process
$e^{-\tau L_i}F(r_i,h(i))\one_{\mathcal A_i}$ is a nonnegative
supermartingale. Stop at $\nu\wedge m$ and keep just the saving
from the first bit. Dropping the term for $\nu>m$ gives
\[
              \sum_{j=1}^m K_j(F)
                    \le F(r,h)-\eta_H\one_{\{h\le H\}} .
\]

For $V(r,h)=h$ use the crossing estimates of
\cite[Lemmas 3.1 and 3.2]{digits},
\begin{equation}\label{eq:passage}
 \mathbf P_\pi(\nu=j)\ll u_j,\qquad
 \mathbf E_\pi[h(j)\one_{\{\nu=j\}}]
        \le 3^{-2}h\,\mathbf P_\pi(\nu=j)+C_1u_j .
\end{equation}
In general, for $x\ge0$ let $\sigma_x$ be the first time
$L_i<-x$. Then $\mathbf P_\pi(\sigma_x=j)\ll(x+2)u_j$.
Indeed the path starting at $x+1$ stays nonnegative up to
time $j$ and ends in $[0,1)$, so \eqref{eq:local} applies.
This gives the first bound at $x=2$. For the second expand
\eqref{eq:flow}. In the term from
$i<j$, group $2+L_i$ into $[v,v+1)$ for integers $v\ge0$.
The multiplier $3^{L_j-L_i}$ is at most $3^{-v}$.
Apply \eqref{eq:local} to the prefix and the first-crossing
bound from level $2+L_i$ to the suffix. Summing
$O((v+2)^2 3^{-v}u_i u_{j-i})$ gives the claim.

At the crossing $-3<L_j<-2$. Therefore
\[
 \sum_{j=1}^m K_j(V)\le a h+B,\qquad
 K_j(V)\ll (1+h)u_j,\qquad a=e^{3\tau}3^{-2}<1 ,
\]
where $B>0$ is fixed. Here $p<41/84$ as verified in
Section~\ref{sec:grid}. Set $H=1+2B/(1-a)$,
$T_0=4B/\eta_H$ and $\Psi=T_0F+4V$. The combined bound is
\[
 \sum_{j=1}^m K_j(\Psi)\le\Psi(r,h)-2(1-a)h.
\]
In fact $T_0\eta_H$ covers $4B$ for $h\le H$, and
$2(1-a)h$ does so otherwise. Since $h>1/4$, we have
$1\le4h\le\Psi\le (T_0C_0+4)h$. This proves both inequalities
in \eqref{eq:kernel} by taking increasing partial sums.
\end{proof}

\begin{proposition}[Terminal level and depth]\label{prop:endpoint}
There is $\omega>0$ such that for each $0<a\le\tau$,
\begin{equation}\label{eq:terminal}
 \mathbf P_\pi(\mathcal A_m,\ L_m=y,\ D_m\ge b)
          \ll_a h\,\exp(ay-\omega b)u_m
\end{equation}
for all admissible initial states, $m\ge0$ and $b,y\in\R$.
Consequently for $n\ge14$, $S\ge30$, $y=n-\pi S$,
\begin{equation}\label{eq:transferred}
 \PP_\pi(R_n,\ S_n=S,\ D_S\ge b)\ll_a \exp(ay-\omega b)u_S .
\end{equation}
\end{proposition}

\begin{proof}
We recall the shift in \cite[Lemma 3.4]{digits}. For some fixed
integer $m_0\ge0$, put $v_m=u_{m+m_0}$. Then
\begin{equation}\label{eq:shift}
      \sum_{j=1}^m K_j(\Psi)v_{m-j}
                \le\delta'\Psi(r,h)v_m,\qquad \delta'<1.
\end{equation}
Choose $b_0>1$ with $\delta b_0^3<1$.
For $j\le(1-b_0^{-2})(m+m_0+1)$ we have
$v_{m-j}\le b_0^3v_m$. For larger $j$ use
$u_j\ll_{b_0} v_m$ and $\sum_{i\ge m_0}u_i\to0$ in
\eqref{eq:kernel}. This proves \eqref{eq:shift} for $m_0$ large.

Choose $\omega>0$ so $\delta'\exp(3\omega)<1$, before fixing $a$.
Induct on $m$ with majorant $C_a\Psi(r,h)\exp(ay-\omega b)v_m$,
simultaneously in the other variables. On $\nu>m$ we need
$b\le2$ and $y\ge-2$. Equation~\eqref{eq:local} bounds this
part by $O((y+4)u_m)=O_a(\exp(ay-\omega b)v_m)$.
For $\nu=j\le m$ put $z=L_j$. Write $D'_{m-j}$ for the
depth of the suffix relative to its initial level, including
time zero. Since $z$ is a new minimum, $D_m=D'_{m-j}-z$.
The suffix has target $y-z$ and required depth $b+z$. As $-3<z<-2$ and $a\le\tau$,
\[
               \exp(a(y-z)-\omega(b+z))
                 \le \exp(ay-\omega b) \exp(3\omega)e^{-\tau z}.
\]
Independence after a fixed prefix and \eqref{eq:shift} now
bound the sum of all crossing terms by $\delta'\exp(3\omega)$ times
the majorant. Take $C_a$ large enough for the noncrossing term,
including $m=0$. This proves \eqref{eq:terminal}.

For \eqref{eq:transferred} fix the first $30$ bits, starting
the intercept at zero. By Lemma~\ref{lem:real} the suffix passes
the test from some residue modulo $M$. Take a union over all
residues. This avoids conditioning the suffix on a residue
that can depend on it. The new target is $y-L_{30}$ and the
depth of the suffix must be at least $b-30$. Indeed,
\[
 D_S=\max\{D_{30},D'_{S-30}-L_{30}\}\le30+D'_{S-30}
\]
since $-L_{30}\le D_{30}\le30$ and $D'_{S-30}\ge0$.
The changes in the exponential and the ratio
$u_{S-30}/u_S$ are bounded. Sum over the finite set of prefixes,
using the fixed-duration identity after \eqref{eq:tilt}.
\end{proof}

\begin{theorem}[Critical moment]\label{thm:moment}
There is a single $\eps>0$ such that for each $0\le t<p$,
\begin{equation}\label{eq:moment}
 \sum_{A\in\RR_n}2^{-\theta S(A)}
    \exp\{\eps(\log3)D_{S(A)}+t\pos{X_n}\}\ll_t u_n .
\end{equation}
\end{theorem}

\begin{proof}
Fix $n\ge30$, $S\ge n$, $y=n-\pi S$ and $b\ge0$.
By \eqref{eq:tilt} and \eqref{eq:transferred} the sum at duration
$S$ with $D_S\ge b$, omitting the depth exponential, is at most
\[
      C_a u_n\exp\{(a-\tau)y+t(\log3)y_+-\omega\max(b,-y)\}.
\]
Take $a=(\tau-t\log3)/2$ for $y\ge0$ and $a=\tau$ otherwise.
This bounds the sum by $O_t(u_n \exp(-k|y|-\omega b/2))$ with
$k=\min((\tau-t\log3)/2,\omega/2)>0$. Group $D_S$ into unit
intervals and take $\eps=\omega/(4\log3)$. The depth sum converges
geometrically, as does the sum over $y=n-\pi S$. The remaining
finitely many small $n$ do not affect the estimate.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:partition}]
Take $\eps_0=\min(\eps,\theta/2)$. For $\theta-\eps_0\le s<s_c$
apply the second identity in \eqref{eq:tilt}. For $s<\theta$
use $-X_n\le(\log3)D_S$. For $s\ge\theta$ take $t=s-\theta<p$.
Equation~\eqref{eq:moment} gives the upper bound, and
\eqref{eq:band} and \eqref{eq:compare} give the remaining estimates.
\end{proof}

\section{Verification of the one-bit inequality}\label{sec:grid}

We now prove Lemma~\ref{lem:barrier}. The calculation concerns
only the two families of integer comparisons
\eqref{eq:gap} and \eqref{eq:cap} below. In particular the range
above the last grid point is handled by an induction.

\subsection{Summing the zero bits}

Use $M=3^{13}$ as above, $R=3^{12}$ and
\[
                   A_0=8/25,\qquad B_0=29/25 .
\]
We shall choose a function $\phi(u,h)$, $0\le\phi\le3$, for unit
classes $u\bmod R$ and $h>1/4$. For $h>128$ put
$\phi(u,h)=1-A_0/h$. Set
\[
 W(r,h)=
 \begin{cases}
 \phi(r\bmod R,h)& (r,h)\text{ admissible},\\
 0&\text{otherwise},
 \end{cases}\qquad
 V(r,h)=\sum_{k\ge0}\gamma^k W(2^{-k}r,h/2^k).
\]
The sum has finite support at each $h$, since $H_{13}\ge1/4$
on units. In particular $0\le V\le3\rho$. Use
$F(r,h)=h^p V(r,h)$, so $F\ll h$ on admissible states.
The identities
\[
 \beta\,2^{-p}=\gamma,\qquad \beta(3/2)^p=\pi,\qquad
 V(r,h)=W(r,h)+\gamma V(d_0(r,h))
\]
cancel the zero successor. After dividing by $h^p$ the desired
saving comes from
\begin{equation}\label{eq:fee}
       \phi(r\bmod R,h)-
       \pi\left(1+\frac1{3h}\right)^p V(d_1(r,h)).
\end{equation}
Only the second term involves the children. Its residues modulo
$M$ are determined by $r\bmod R$, since the one bit multiplies
$r$ by three before adding one.

We use the rational bounds
\begin{gather*}
 P_0=10^9,\quad V_0=10^8,\quad
 P_+=630929755,\quad Q_+=369070248,\quad R_-=1584962499,\\
 \frac{630929752}{P_0}<\pi<\frac{P_+}{P_0},\qquad
 \gamma\le Q_+/P_0,\qquad \rho\ge R_-/P_0,\qquad
                         0<p<41/84 .
\end{gather*}
For example one may bound $\log2$ and $\log3$ by summing
$2\sum_{j=0}^{19} t^{2j+1}/(2j+1)$ with $t=(x-1)/(x+1)$
and adding at most $2t^{41}/(41(1-t^2))$ to the upper end.
The last inequality follows from
$(R_-/P_0-1)^{84}3^{41}>1$ and $p=-\log_3(\rho-1)$.

\subsection{The integer comparisons}

Define $m_i=(128+(i\bmod128))2^{\floor{i/128}}$,
$t_i=m_i/512$ and $w_i=3m_i+512$ for $0\le i\le1152$.
Then $t_0=1/4$, $t_{1024}=64$ and $t_{1152}=128$.
On $I_i=(t_{i-1},t_i]$, $1\le i\le1152$, put
$\phi(u,h)=v_{i,u}/V_0$. The only proposed data are integers
$0\le v_{i,u}<3V_0$ for these $i$ and the $354\,294$ unit
classes $u\bmod R$.

For $D=2^{44}$ compute $b_0(0)=0$. For $0\le j<13$ and
$0\le y<3^{j+1}$ write $z_a=((2^ay-1)/3)\bmod3^j$
when $2^ay\equiv1\bmod3$. Compute
\[
 b_{j+1}(y)=
 \max\left(\{0\}\cup\left\{
 \left\lfloor\frac{D+3b_j(z_a)}{2^a}\right\rfloor:
 1\le a\le j+3,\ 2^a y\equiv1\bmod3\right\}\right).
\]
In fact $b_j(y)=D H_j(y)$ for every $D=2^m$ with $m\ge29$.
To see this, take the first $l\le j$ with $H_l(y)=H_j(y)$.
If $l>0$ the maximizing word at depth $l$ is a record,
so its duration is at most $29$ by Lemma~\ref{lem:clock}.
Its intercept is a multiple of $2^{-29}$, as is the zero value
at $l=0$.
Now induct on $j$ in \eqref{eq:bell}. Taking the maximum
commutes with rounding down, and the maximum is already integral
after scaling. The exponent $29$ is best possible. By
Proposition~\ref{prop:duration} the first thirteen gaps of
Theorem~\ref{thm:slow} form a record. They have least start
$961634209$, endpoint $2855725$ and
\[
           2^{29} H_{13}(2855725)=148175693,
\]
an odd integer. These values can also be checked directly
with \eqref{eq:affine} and \eqref{eq:bell}.

For $0\le k<10$ put $a=k+1$, $d_a=512\cdot2^a$,
$y=(3u+1)2^{-a}\bmod M$. Define $M_{ik}$ as the least
nonnegative integer $z$ satisfying
\[
           (P_+ Q_+^k)^{84} w_{i-1}^{41}
             \le z^{84} (P_0^k)^{84} (3m_{i-1})^{41}.
\]
Thus $M_{ik}/P_0$ bounds the coefficient
$\pi\gamma^k(1+1/(3h))^p$ on $I_i$.

Set $E_{iuk}=0$ if $b_{13}(y)d_a\ge D w_i$. Otherwise
$E_{iuk}$ is the maximum of zero and the following integers.
\begin{itemize}
\item Include $v_{j,\,y\bmod R}$ for $1\le j\le1152$ with
      $2^a m_{j-1}<w_i$ and $w_{i-1}<2^a m_j$.
\item If $w_i>128 d_a$, include
      $\ceil{V_0(25w_i-8d_a)/(25w_i)}$.
\end{itemize}
Indeed the child height is in $(w_{i-1}/d_a,w_i/d_a]$.
The first test for zero rules out strict admissibility throughout.
The two intersection tests give exactly the grid cells met by
this interval. Above $128$ the formula for $\phi$ is increasing.
The rule allows both kinds of candidates if an interval
straddles $128$. Here $w_{1066}/d_1=128$ exactly. Thus for
$a=1$ the next interval lies wholly above $128$, and for
$a\ge2$ all child heights lie below $128$.
For $k\ge10$ the child height is at most $385/2^{11}<1/4$.
Our first test, for all $i,u$ in the table, is
\begin{equation}\label{eq:gap}
                 \sum_{k=0}^9 M_{ik}E_{iuk}< P_0v_{i,u}.
\end{equation}
It implies $v_{i,u}>0$ and gives a uniform saving of at least
$1/(P_0V_0)$ in \eqref{eq:fee} on $1/4<h\le128$.

Write $T_k=\ceil{P_0(Q_+/P_0)^k}$. The second test, for
$1025\le i\le1152$ and all unit classes $u\bmod R$, is
\begin{equation}\label{eq:cap}
 25m_{i-1}\sum_{k=0}^8 T_k v_{i-128k,\,2^{-k}u\bmod R}
      +29\cdot512 P_0 V_0
            \le 25m_{i-1}R_- V_0 .
\end{equation}
Here the residues in the nine terms are successive halvings of
a single residue. Maximizing each term separately would discard
this information.

\subsection{All heights above the grid}

For $64<h\le128$, $h\in I_i$, the first nine heights $h/2^k$
belong to $I_{i-128k}$ and later terms in $V$ vanish. Removing
the admissibility tests can only increase the first nine terms.
After division in \eqref{eq:cap} we obtain, for every unit $r$,
\[
             V(r,h)\le \frac{R_-}{P_0}-\frac{B_0}{t_{i-1}}
                       \le \rho-\frac{B_0}{h}.
\]
This last bound propagates to every $h>64$. In fact for $h>128$
the recursion gives
\[
           V(r,h)\le 1-\frac{A_0}h+
               \gamma\left(\rho-\frac{2B_0}h\right)
                 \le \rho-\frac{B_0}h
\]
as $1+\gamma\rho=\rho$ and $A_0+2\gamma B_0\ge B_0$.
Induct on the number of halvings required to reach $(64,128]$.

For the one successor we now have
\[
 \pi V(d_1(r,h))\le 1-\frac{2B_0\pi}{3h+1}
             \le 1-\frac{A_0+p/3+1/500}{h}\qquad(h>128).
\]
The latter inequality uses
$A_0+p/3+1/500\le 2B_0\pi\cdot128/385$, checked with the rational
bounds above. Concavity gives $(1+1/(3h))^p\le1+p/(3h)$.
Thus \eqref{eq:fee} is at least $1/(500h)$.
Since $h^p\ge1/4$ on the admissible range, we may take
\[
              \eta_H=\tfrac14\min\{1/(P_0V_0),1/(500H)\}.
\]
This finishes the analytic part of Lemma~\ref{lem:barrier}.

\subsection{Reproducing the finite calculation}\label{sec:replay}

The directory \texttt{checks} contains a generator and separate
integer checks. To describe the witness compactly, begin with
zeros and sweep $i$ in increasing order. Compute the proposed
row simultaneously from the available rows, using the already
updated rows below $i$. Form
\[
 z=35+\left\lceil P_0^{-1}\sum_k M_{ik}E_{iuk}\right\rceil .
\]
In the proposal only, a child interval lying wholly above $128$
uses the upper endpoint even if the admissibility cutoff would
remove it. In the first $65$ sweeps replace the old entry $v$
by $\max(1,z+\operatorname{trunc}((z-v)/4))$, truncating towards
zero. Then use $z$ alone through sweep $198$. The implementation
also computes an auxiliary singleton row at $1/4$ which never
enters any of the $1152$ rows above it. No convergence property
of this search is used.

The following results are for the table without the auxiliary row.
\[
\begin{array}{lr}
\toprule
 \text{entries tested in \eqref{eq:gap}}&408\,146\,688\\
 \text{potential terms}&4\,081\,466\,880\\
 \text{terms with } b_{13}(y)d_a<Dw_i&1\,535\,665\,094\\
 \min v_{i,u},\ \max v_{i,u}&35,\quad122\,803\,888\\
 \text{minimum right minus left in \eqref{eq:gap}}&35\,000\,000\,000\\
 \text{comparisons in \eqref{eq:cap}}&45\,349\,632\\
\bottomrule
\end{array}
\]
If $C_i$ is the largest sum in \eqref{eq:cap} over $u$ divided
by $P_0V_0$, the minimum of $(R_-/P_0-C_i)t_{i-1}$ occurs at
$i=1025$ and equals
$1819840929922347/1562500000000000>29/25$.

The generator \texttt{sharp\_grid.cpp} rechecks the proposal
by modular inverses. With \texttt{REPLAY}, a second pass
(\texttt{sharp\_replay.h}) generates the predecessor bounds in
the opposite direction at scale $2^{42}$. For fixed $a$,
each predecessor $z\bmod 3^j$ contributes to the unique
$y=(3z+1)2^{-a}\bmod 3^{j+1}$. Conversely the condition
$2^a y\equiv1\bmod3$ recovers just this predecessor.
The same inversion enumerates the terms in \eqref{eq:gap}
by child instead of parent. The strict cutoff, including the
exclusion of ties, is unchanged since both scales are exact.
The two passes agree on the number of retained terms, the
least gap and the $128$ maxima. These passes include the extra
$354\,294$ entries of the auxiliary row. The program
\texttt{integer\_check.cpp} accepts just the $1152$ rows from a
pipe, recomputes $b_j$ at $2^{44}$ and tests the two displayed
comparisons directly. The drivers \texttt{sharp\_rate.py} and
\texttt{integer\_input.py} produce the same multipliers by
binary search and integer Newton iteration, respectively.
Both verify rounding by integer powers.

The bounds $v<3V_0$, $\sum_{k=0}^9 M_{ik}<2P_0$ and
$\sum_{k=0}^8 T_k\le2P_0$ keep the weighted sums below $6P_0V_0$.
The direct check compares $b_{13}(y)$ with $w_i(D/d_a)$
and computes the largest allowable sum in \eqref{eq:cap}
in arbitrary precision before using fixed-width integers.
The code, build commands, format of the witness and further
bounds on intermediate values are given in the accompanying
files. These computations establish \eqref{eq:gap} and
\eqref{eq:cap} and complete the proof of Lemma~\ref{lem:barrier}.

\subsection{A shorter witness}\label{sec:packed}

Two observations reduce the work needed to check a proposed
table. First put $y_a=(3u+1)2^{-a}\bmod M$. The thresholds
$2^aH_{13}(y_a)$ are nondecreasing in $a$, by the doubling
inequality in Lemma~\ref{lem:real}. They agree in pairs
$(1,2),(3,4),\ldots$. Indeed $y_{2j+2}\equiv1\bmod3$,
so every possible last exponent there is even. Reducing the
last exponent by one doubles the intercept and sends the
endpoint residue from $y_{2j+2}$ to $2y_{2j+2}$. Conversely,
increasing the last exponent by one reverses this operation.
Using \eqref{eq:bell} before truncation gives
$H_{13}(2y_{2j+2})=2H_{13}(y_{2j+2})$. For fixed $i,u$ the
terms passing the cutoff form an initial segment of pairs.
For each $u$ store only rows passing the first cutoff. They
form a possibly empty final segment since $w_i$ increases.
For instance, $u=R-1$ gives $y_1=M-1$ and the all-ones word
attains $H_{13}(y_1)=(3/2)^{13}-1$. Twice this value exceeds
$385$, so the whole column is omitted. This is the only such column.
For $u\ne R-1$ we have $y_1\not\equiv-1\bmod M$, so the
all-ones word is unavailable. A shorter word has intercept at
most $(3/2)^{12}-1$. Among thirteen-step words with at least
one gap larger than one, the maximum without a residue constraint
is attained by $(2,1,\ldots,1)$. Indeed decreasing any gap
increases the intercept, and moving the single two one place
earlier increases it by \eqref{eq:affine}. Thus
$2H_{13}(y_1)\le2((5/4)(3/2)^{12}-1)<385$ and the last row
is retained. In all omitted rows the left side of
\eqref{eq:gap} vanishes.

Second, each child interval meets at most two consecutive
grid cells. Put $d=2^{\floor{(i-1)/128}}$, so $d\mid w_{i-1}$
and $w_i-w_{i-1}=3d$. If $2^a m_j>w_{i-1}$, then
\[
  256\cdot 2^{a+\floor{j/128}}>2^am_j>w_{i-1}\ge384d .
\]
Hence $2^{a+\floor{j/128}}\ge2d$. The first boundary strictly
above $w_{i-1}$ is a multiple of $d$, and the next is at least
$2d$ farther. Two such boundaries cannot both be interior.
Of the $11\,520$ intervals, $4821$ meet no grid cell, $2680$
meet one and $4019$ meet two.

For the witness in Section~\ref{sec:replay} the entries lie
between $35$ and $122\,803\,888$, and the least saving is
$35P_0$. In this table replace each omitted entry by $35$
and round each retained entry down to a multiple of $35$.
All entries decrease weakly.
The cap and the left side of the gap test are monotone in the
entries. The right side of the gap test loses at most $34P_0$
on retained rows, less than the original saving of $35P_0$.
The retained quotient by $35$ fits in $22$ bits. The program
\texttt{compact.cpp} stores the $313\,677\,563$ such quotients
in $862\,613\,299$ bytes and repeats both checks using only the
packed values and the default $35$. It uses $2^{29}$, the smallest
scale representing every intercept maximum exactly through
depth thirteen. The least gap on retained rows is now
$1\,479\,539\,907$ and the least value of $(R_-/P_0-C_i)t_{i-1}$
is $36397337942331/31250000000000$ at $i=1025$.
A second reader, \texttt{packed\_orbit.cpp}, compares every
field of the packed stream with its original quotient, checks
the six zero padding bits and recomputes both inequalities
from the decoded fields. It tests all ten exponents at every
position, including the omitted rows.

\subsection{Why the residue matters}

Can one remove the residue coordinate from the potential on
admissible states? A test on four residues already gives a negative
answer. We need no regularity of the potential.

\begin{proposition}[Residue dependence]\label{prop:scalar}
Write $\mathcal D=\{1/4,1/2,5/4,7/8\}$, viewed also as residues modulo
$3^{13}$ by inverting the denominators. For every $F$ as in Lemma~\ref{lem:barrier} there
exist $r,s\in\mathcal D$ and $h\le1024$ such that both $(r,h)$ and
$(s,h)$ are admissible and
\[
                    F(s,h)>\frac{20001}{20000}F(r,h).
\]
\end{proposition}

\begin{proof}
For $d\in\mathcal D$ we have $H_{13}(d)\le d$. Indeed $\mathcal D\cup\N_0$
is closed under every allowed step $d\mapsto(2^a d-1)/3$ of
\eqref{eq:bell}, where $\N_0$ denotes the nonnegative integers.
The only nonintegral images are $1/2$ and $1/4$, from $5/4$
and $7/8$ with $a=1$. Induction gives $H_j(d)\le d$ throughout
this set, interpreting $d$ modulo $3^j$ on the left.

Let $\psi$ be zero outside $[2,8192]$ and interpolate linearly
between the following points, in order of increasing~$t$.
\[
\begin{array}{c|rrrrrrr}
 t    &2&3&4&6&8&12&16\\
 \psi(t) &0&85&93&150&159&202&215\\
 \midrule
 t    &24&48&96&192&384&768&8192\\
 \psi(t) &249&295&340&381&412&418&0
\end{array}
\]
For $2\le t\le8192$,
\[
        483 \psi(t)\le250\big(\psi((3t+8)/2)+\psi(t/2)\big).
\]
Indeed the difference of right and left is affine between
breakpoints. Substitution at the $25$ points in this interval
of the forms $b,2b,(2b-8)/3$, for abscissae $b$ in the table, gives
minimum $157/8$ at $384$.
Put $c=20001/20000$. We have $250c\le483\beta$ by
$\beta(3/2)^p=\pi$ and the bounds of Section~\ref{sec:grid},
since $(3/2)^{41}<(483\cdot630929752/(250cP_0))^{84}$.

Suppose the claimed pair does not exist. Fix the saving
$\eta_{1024}>0$ in \eqref{eq:drift}. We prove by induction on
$m\ge0$, simultaneously for all admissible $(r,h)$ with
$r\in\mathcal D$, that
\[
                 m\eta_{1024} \psi(8h)\le418cF(r,h).
\]
This holds for $m=0$. At any height above $1024$ the left
side vanishes, including when a successor reaches such a height.
For $1/4<h\le1/2$ apply \eqref{eq:drift} at $s=1/4$.
The one successor has residue $7/8$ and is admissible.
The zero successor has $\psi(4h)=0$. For $1/2<h\le1024$
take $s=1/2$. Both successors are admissible, of residues
$5/4$ and $1/4$. In the first case the zero successor needs
only $F\ge0$. In both cases apply the inequality for $\psi$
at $8h$ and the induction hypothesis on the admissible successors.
Using $250c\le483\beta$ and $F(s,h)\le c F(r,h)$ gives
\[
 m\eta_{1024} \psi(8h)\le418\beta
       \big(F(d_0(s,h))+F(d_1(s,h))\big)
     \le418\big(c F(r,h)-\eta_{1024}\big).
\]
Since $\psi\le418$, this gives the next step.
Taking $r=1/4$, $h=3/8$ and $m\to\infty$ contradicts $\psi(3)=85$.
\end{proof}

\section{Counts, power sums and the sign of the change}\label{sec:count}

\subsection{First appearance}

\begin{proof}[Proof of Theorem~\ref{thm:labels}]
Take $Y=3^N$ first. Fix $d>0$ so both $\theta-d$ and
$\theta+d$ belong to the first range of
Theorem~\ref{thm:partition}. For either $s=\theta\pm d$ we have
\[
 \#(\NN_n\cap[1,3^N])\le 3^{sN}\sum_{x\in\NN_n}x^{-s}
       \ll 3^{\theta N}u_n\,3^{(s-\theta)(N-n)} .
\]
Increasing the constant covers the finitely many early depths.
Using the smaller of the two bounds gives
\begin{equation}\label{eq:arrival}
      \#(\NN_n\cap[1,3^N])\ll 3^{\theta N}u_n\,3^{-d|N-n|}.
\end{equation}
For $n\ge N/2$ sum the geometric factor with $u_n\ll u_N$.
The remaining terms are exponentially small relative to
$3^{\theta N}u_N$. Disjointness of the arrival sets gives the
upper bound for $P$. If $b(x)\ge1/Y$ then $x\in P$ and
$x\le Y/3$.

For the lower bound use \eqref{eq:band} at $n=N-k$, where $k$
is a large fixed integer. Each word counted there has a distinct
least start and its score is at least $c_*2^{-S-1}\ge3^{-N}$
for $3^k\ge2^{D+1}/c_*$. Hence the number of such labels is
$\gg3^{\theta N}u_N$. Monotonicity gives both counts for
$3^N\le Y<3^{N+1}$.

At $\theta$ both series converge by summing the two estimates
on new labels in Theorem~\ref{thm:partition}, since $b$ equals
the score on arrival. Larger powers only decrease the terms.
For $0<s<\theta$ the lower bounds \eqref{eq:band} and
\eqref{eq:compare} alone show
\begin{equation}\label{eq:diverge}
            \sum_{x\in\NN_n}\mu_n(x)^s
                 \gg_s 3^{(\theta-s)n}u_n\longrightarrow\infty .
\end{equation}
This proves divergence of both series even outside the range
of Theorem~\ref{thm:partition}.

For the two critical tails we only need rather coarse bounds on
arrival time. When $x\in\NN_n$ and $n\ge2$,
\[
                  2^n\le x<2^{3n}.
\]
Indeed its parent has duration at least $n-1$ and the lift is
positive. The upper bound follows from $S<3n$.
If $x>Y\ge3^N$ then $n>N/2$ for all large $N$, giving an
upper bound $O(\sum_{n>N/2}u_n)=O(N^{-1/2})$. Conversely for
$2N+3\le n\le3N+3$ every new label exceeds $3^{N+1}>Y$.
The lower estimate for the new scores at $\theta$ summed over
these depths gives $\gg N^{-1/2}$, as required.
\end{proof}

The first-power variation bound is in
\cite[Theorem 3.4]{component}. The critical exponent allows
control of the smaller powers as well. The identification
$f(x)>0$ exactly on permanent winners is proved in
\cite[Theorem 1.1]{component}. Here we need only eventual
membership in the sets of labels.

\begin{corollary}[Variation and limiting support]\label{cor:variation}
Write $f(x)=\lim_n\mu_n(x)$ and $\XX_\infty$ for the positive
odd integers setting a record at every depth. For all $s\ge\theta$,
\[
 \lim_{n\to\infty}\sum_x|\mu_n(x)-f(x)|^s=0,\qquad
 \sum_{n\ge1}\sum_x|\mu_{n+1}(x)^s-\mu_n(x)^s|<\infty .
\]
Also
\[
 \sum_{n\ge1}\sum_{x\in\XX_n\triangle\XX_{n+1}}x^{-\theta}<\infty,
 \qquad
 \lim_{n\to\infty}\sum_{x\in\XX_n\triangle\XX_\infty}x^{-\theta}=0 .
\]
For $0<s<\theta$ the sum $\sum_x\mu_n(x)^s$ tends to infinity.
\end{corollary}

\begin{proof}
The interval of appearances and monotonicity thereafter give
the pointwise limit, the majorant $b(x)^s$ for the first sum
and the bound $2b(x)^s$ for each coordinate's total variation.
Membership changes at most twice, and each permanent winner
eventually becomes its own least representative. Use dominated
convergence and Theorem~\ref{thm:labels}. The last assertion
follows from \eqref{eq:diverge}. For $s\ge s_0$ the same proof
uses only Corollary~\ref{cor:subunit} and applies also to the
two set estimates with $x^{-s}$ in place of $x^{-\theta}$.
\end{proof}

\subsection{A whole ternary period}

Take $y$ odd in $1\le y<2\cdot3^n$. Each residue modulo $3^n$
occurs once. Write
\[
 \Delta_n(y)=H_n(y)-H_{n-1}(y),\qquad
 J_n(s)=3^{-n}\sum_y\Delta_n(y)^s,\qquad J_n=J_n(1).
\]
By the bijection with the positive rows,
\begin{equation}\label{eq:total}
 A_n:=\sum_x\mu_n(x)
         =\sum_y\log\frac{y-H_{n-1}(y)}{y-H_n(y)}.
\end{equation}
Indeed $y-H_n(y)=G(A)x(A)>0$ on a positive row and
$y-H_{n-1}(y)=G(A)(x(A)+g(A))$. At all other rows
the ratio is one, with positive denominator by attainment.
For $n\ge1$ set
\[
 B_n=\sum_{x\in\NN_n}\mu_n(x),\qquad
 \LL_n=\sum_{x\in\XX_n}(\mu_n(x)-\mu_{n+1}(x)),\qquad
 \lambda=3^{\theta-1}<1 .
\]

\begin{proposition}[Mean jumps and arrivals]\label{prop:jumps}
For fixed $s\ge\theta-\eps_0$,
\begin{equation}\label{eq:jumps}
 J_n(s)=3^{(s-1)n}\sum_{A\in\RR_n}2^{-sS(A)}g(A)^s
                    \asymp_s 3^{(s-1)n}Z_n(s).
\end{equation}
In particular $J_n(s)\asymp_s\lambda^nu_n$ throughout
$\theta-\eps_0\le s<s_c$, and
\[
              J_n\asymp B_n\asymp\sum_{j>n} B_j
                           \asymp\lambda^n u_n .
\]
\end{proposition}

\begin{proof}
Use $\Delta_n=Gg$ and one record per positive row.
The upper comparison follows from $g\le1/3$ and the lower one
from $Z_n(s,c_s)$ in Theorem~\ref{thm:partition}. The exponential
factors cancel to give $\lambda^n$ in the first range. Take
$s=1$ for arrivals and sum the geometric tail, using the first
term for a lower bound.
\end{proof}

If the sum for $J_n$ is restricted to $|S-\rho n|\le D$, it
equals $2C_n(D)$ in the notation of \cite[Section 10]{digits}.
The coefficient there uses $2^{-S-1}$ for one starting class
among all integers. In \eqref{eq:jumps} the weight is $2^{-S}$,
corresponding to odd starts. The unrestricted upper bound is
what we need to control all arrivals.

The corrected upper bounds in \cite[Theorem~3.4]{component}
decrease strictly at every positive depth. We show that the
total score $A_n$ itself decreases strictly for all sufficiently
large $n$. The key estimate is $B_{n+1}/\LL_n=O(1/n)$, with
arrivals counted over all durations.

\begin{corollary}[Eventual strict decrease]\label{cor:loss}
For every sufficiently large $n$,
\begin{equation}\label{eq:decrease}
 A_n-A_{n+1}=\LL_n-B_{n+1}=\LL_n(1-O(1/n))>0.
\end{equation}
With $\mu_\infty=f$ and $A_\infty=\sum_x f(x)$, uniformly
for $n<m\le\infty$,
\[
 A_n-A_m\gg\lambda^n(n+1)^{-1/2},\qquad
 \|\mu_n-\mu_m\|_1=(A_n-A_m)(1+O(1/n)).
\]
\end{corollary}

\begin{proof}
Here we use the old-label loss estimate
$\LL_n\gg\lambda^n(n+1)^{-1/2}$ of
\cite[Proposition 10.2]{digits}. In that estimate all realizations
are scored at their actual starting integer. For $x\in\XX_n$
the next word, if still a record, also has $x$ as its least
representative. Hence the loss there is exactly our $\LL_n$.
Separate old labels and new ones in \eqref{eq:total}. The ratio
$B_{n+1}/\LL_n$ is $O(1/n)$ by Proposition~\ref{prop:jumps}.
This proves \eqref{eq:decrease}. The decrease to any later
level is at least the first decrease, also in the limit by
Corollary~\ref{cor:variation} at $s=1$. Since scores on $\XX_n$
cannot increase, the difference between the norm and the signed
decrease is twice the mass of the later vector outside $\XX_n$.
It is bounded by $2\sum_{j>n}B_j$. Divide by the first decrease.
\end{proof}

The following small values illustrate the distinction between
the number of labels and their total score. In the last column
$\LL_0=0$ by convention. The logarithms are rounded.
\[
\begin{array}{r@{\quad}rrr@{\qquad}rrr}
\toprule
 n&|\XX_n|&|\NN_n|&|\bigcup_{j\le n}\XX_j|&
        A_n&B_n&\LL_{n-1}\\
\midrule
 1&2&2&2&0.393043&0.393043&0\\
 2&4&3&5&0.400423&0.112741&0.105361\\
 3&8&5&10&0.428422&0.057852&0.029853\\
 4&18&13&23&0.416371&0.058472&0.070523\\
 5&48&34&57&0.422939&0.039792&0.033224\\
 6&134&94&151&0.412427&0.035890&0.046402\\
 7&372&262&413&0.433467&0.031956&0.010916\\
 8&1050&758&1171&0.449084&0.029921&0.014304\\
 9&3026&2183&3354&0.463225&0.026262&0.012121\\
\bottomrule
\end{array}
\]
Thus $A_4<A_3$ and $A_5>A_4$. Corollary~\ref{cor:loss}
gives no numerical starting point for strict decrease. It also
leaves the value of the limit open. In the component
interpretation of \cite{component}, a positive contribution
from another component would be compatible with this result.

\section{A measure carried by infinite records}\label{sec:limit}

We now use Theorem~\ref{thm:survival} to construct a probability
on paths. Conditioning will change the typical size of $L_i$.
We keep track of the cost of this change on each cylinder.

\subsection{Parity as an address}

We use the parity conjugacy studied in \cite{conjugacy}.
The parity sequence under $T$ is an isometry from $\Z_2$ onto
$\{0,1\}^{\N_0}$, with distance $2^{-i}$ at the first differing
bit $i$, starting at zero. Indeed, on a fixed prefix of length
$i$ the two endpoints differ by $3^{N_i}2^{-i}$ times the
difference of the inputs. Hence the two lifts of a residue modulo
$2^i$ to residues modulo $2^{i+1}$ give opposite next bits.
Induction and compactness give existence and uniqueness for
each infinite parity sequence. In particular the image in
$\Z_2$ of an $i$-bit cylinder has diameter exactly $2^{-i}$.
We use the same notation for sets on either side of this
identification.

For $c\ge0$ the closed set $\bigcap_{n\ge1}E_n(c)$ is precisely
the set of infinite record paths of advantage at least $c$.
The extra one in the definition of $E_n(c)$ is essential here.
In particular $\KK=\bigcap_{n\ge1}E_n(0)$. This proves the
assertion about $\KK\cap\OO$ in Theorem~\ref{thm:paths}.
On a positive integer path, \eqref{eq:affine} gives
$U^nx\ge e^{X_n}x$, proving the escape assertion under
\eqref{eq:gain}.

\begin{proposition}[Cylinder bound]\label{prop:path}
For some $c,C>0$ there is a probability $\nu$ with
$\nu(\bigcap_{n\ge1}E_n(c))=1$ such that for every $i$-bit
word $w$,
\begin{equation}\label{eq:nu}
         \nu([w])\le C\big(1+\log(1+h(i))\big)
                                    \mathbf P_\pi([w]).
\end{equation}
Here and below $h(0)=0$.
\end{proposition}

\begin{proof}
Choose $c$ from the central lower bound in
Theorem~\ref{thm:survival}. For all large $n$ condition
$\mathbf P_\pi$ on $E_n(c)$. For $2i\le n$, a path in
$[w]\cap E_n(c)$ must pass the intercept test on at least
$n-i$ more bits. By independence, \eqref{eq:cont} and
\eqref{eq:coin} the conditional probability of $[w]$ is at most
\[
    \mathbf P_\pi([w])\cdot
    \frac{O((1+\log(1+h(i)))/\sqrt{n-i+1})}{\mathbf P_\pi(E_n(c))}
       \ll \mathbf P_\pi([w])\big(1+\log(1+h(i))\big).
\]
Take a weakly convergent subsequence of the conditional laws
on the compact metric space of bits. Cylinders and each fixed
$E_j(c)$ are clopen, and $E_j(c)$ has conditional probability
one for $n\ge j$. Passing to the limit proves the claim.
\end{proof}

We will use \eqref{eq:nu} also at a variable bit time. Suppose
that on $A$ one can exhibit a prefix of length $i\le n$ whose
entire cylinder lies in $F$ and for which
$1+\log(1+h(i))\le K$. Using all shortest such prefixes gives
disjoint cylinders, so
\begin{equation}\label{eq:stop}
                        \nu(A)\le CK\,\mathbf P_\pi(F).
\end{equation}
For example, when $L_j\ge-R$ up to time $i-1$ and $L_i\le b$,
with $R,b\ge0$, \eqref{eq:flow} gives a permissible bound
\begin{equation}\label{eq:logcost}
               K=1+\log(1+n)+(\log3)(R+b).
\end{equation}

\subsection{Excursions of the centered walk}

We need an upper exit bound with a factor reflecting the
initial distance to the lower boundary.

\begin{lemma}[An upper exit]\label{lem:ramp}
Suppose $R\ge0$, $0<t\le1$, $t(R+1)\le1$ and $tb\ge1$.
For the walk $Y_i=R+L_i$,
\[
 \mathbf P_\pi\big(\exists i\le n:\ Y_i\ge b,\
                     Y_j\ge0\ (0\le j<i)\big)
       \le 8(R+1)t\exp(t^2n-tb).
\]
\end{lemma}

\begin{proof}
Put $F_t(y)=e^{t(y+1)}-e^{-2t(y+1)}$. This is nonnegative on
$[-1,\infty)$, is at most $4t(R+1)$ at $R$, and is at least
$e^{tb}/2$ on $[b,\infty)$. For $|x|\le1$,
\[
              e^x\le1+x+x^2,\qquad e^{-2x}\ge(1-x)^2 .
\]
The first follows from the exponential series and $e<3$,
the second by squaring $e^{-x}\ge1-x\ge0$.
For $W=\xi_0-\pi$, centering therefore gives
\[
       \mathbf E_\pi e^{tW}\le 1+t^2\sigma^2
                    \le \min(e^{t^2},\mathbf E_\pi e^{-2tW}).
\]
It follows that $\mathbf E_\pi F_t(y+W)\le e^{t^2}F_t(y)$ for
$y\ge0$. Stop $e^{-t^2 i}F_t(Y_i)$ on first leaving $[0,b)$
or at $n$, whichever comes first. The stopped variable is
nonnegative even at a lower exit, since a step is at least $-1$.
Its expectation is at most $F_t(R)$. The upper exit contributes
at least $e^{tb-t^2 n}/2$ times its probability.
\end{proof}

\begin{proposition}[Growth under the limiting law]\label{prop:growth}
For $\nu$-almost every path the walk is bounded below, and
for every sufficiently large $k$ and all $4^k\le i\le4^{k+1}$,
\begin{equation}\label{eq:envelope}
        \frac{2^k}{(k+1)^2}<L_i<8\cdot 2^k\sqrt{\log(k+1)} .
\end{equation}
\end{proposition}

\begin{proof}
At a new negative minimum at time $i$ we have $h(i)\le i$
by \eqref{eq:flow}. Almost surely under $\nu$ the intercept
tests up to $i$ hold. The probability under $\nu$ of such a
minimum is therefore $O((1+\log(1+i))u_i)$ by \eqref{eq:nu}
and \eqref{eq:low}. The sum is finite. By Borel--Cantelli,
$\inf_i L_i>-\infty$ almost surely.

Fix a nonnegative integer $R$ and consider failures of
\eqref{eq:envelope} on paths with $\inf_i L_i\ge-R$.
Set $v=2^k$, $m=v^2$, $a=v/(k+1)^2$ and
$b=8v\sqrt{\log(k+1)}$. If the lower bound fails, take the first
$i\in[m,4m]$ with $L_i\le a$. This prefix forces
$\min_{j\le m}L_j\ge-R$ on its cylinder and, by \eqref{eq:logcost},
allows $K\ll_R a$ for large $k$. Thus \eqref{eq:walk} and
\eqref{eq:stop} bound the probability by $O_R(a/v)$.

For the upper bound take the first crossing of $b$ by $L_i$
up to $4m$. Then $L_i\le b+1$, so $K\ll_R b$. The cylinder
forces $R+L$ to reach at least $b$ before a lower exit. In
Lemma~\ref{lem:ramp} take $t=\sqrt{\log(k+1)}/v$ and $n=4m$.
The resulting probability under $\nu$ is
\[
              \ll_R bt\exp(4mt^2-tb)
                    =\frac{8\log(k+1)}{(k+1)^4}.
\]
Both error bounds are summable over $k$. Apply Borel--Cantelli
and take the union over $R$.
\end{proof}

Since $n\le S_n<3n$, evaluation at $i=S_n$ in
\eqref{eq:envelope} yields
$X_n>0$ eventually and $\log X_n/\log n\to1/2$.
In particular $\nu(\KK_c^+)=1$. All estimates in this
section are independent of the integer calculation.

\section{Hausdorff measures}\label{sec:gauges}

For a cost $g(r)$ tending to zero as $r\downarrow0$ we use
$\HH^g$, defined by countable covers with cost $g(\diam U)$
per set and maximum diameter tending to zero, with $g(0)=0$.
Only the values near zero matter. Write $\ell=\log(1/r)$ and put
\[
 g_{a,b}(r)=r^\theta\exp(a\ell^b),\qquad
 G_B(r)=r^\theta\exp\!\left(B\sqrt{\ell\log\log\ell}\right).
\]

\begin{theorem}[Finer measures]\label{thm:fine}
For the $c>0$ of Proposition~\ref{prop:path},
\begin{align}
 \HH^{G_B}(\KK_c^+)&=\HH^{G_B}(\KK)=\infty
                                &&(B\ge16(\tau+2)),\label{eq:inf}\\
 \HH^{g_{a,b}}(\KK_c^+)&=0
                                &&(a\ge0,\ 0\le b<1/2).\label{eq:sub}
\end{align}
In fact \eqref{eq:sub} holds for every $c>0$ and
$\HH^\theta(\{x\in\KK:X_n\ge0\text{ infinitely often}\})=0$.
For the whole set there is an $a_0>0$ such that
\begin{equation}\label{eq:third}
                    \HH^{g_{a,1/3}}(\KK)=0\qquad (0<a\le a_0).
\end{equation}
Only \eqref{eq:third} in this theorem uses the integer calculation.
\end{theorem}

\begin{proof}[Proof of the infinite-measure assertion]
Use $\nu$ from Proposition~\ref{prop:path}. At length $i$ write
$[z]_i$ for the cylinder containing $z$. Almost surely, for
$4^k\le i<4^{k+1}$ and $k$ large, set $b_k=8\cdot2^k\sqrt{\log(k+1)}$.
By Proposition~\ref{prop:growth}, \eqref{eq:logcost} and
\eqref{eq:tilt},
\[
      \nu([z]_i)\ll b_k\,2^{-\theta i}\exp(\tau b_k).
\]
Indeed the lower bound $-R$ on the walk may depend on $z$
but $1+\log(1+4^{k+1})+R\log 3\le b_k$ eventually.
With $\ell=i\log2$ we have
$b_k\le16\sqrt{\ell\log\log\ell}$ for large $k$, since then
$\ell\ge4^k/2$ and $\log\ell\ge\sqrt{k+1}$.
Consequently $\nu([z]_i)/G_B(2^{-i})\to0$ almost surely.

For any $M>0$ take a subset of $\KK_c^+$ of $\nu$-mass at
least $1/2$ on which $M\nu([z]_i)\le G_B(2^{-i})$ for all
$i\ge i_0$, with $i_0$ fixed. Any set of positive diameter
$\le2^{-i_0}$ meeting this subset has diameter $2^{-i}$ for
some $i\ge i_0$ and lies in such a cylinder. Singletons have
zero mass by the same estimate on the subset of full measure
where the ratio tends to zero. Every sufficiently fine cover thus
costs at least $M/2$. This proves \eqref{eq:inf}, and also gives
infinite $s$-dimensional measure for $0<s<\theta$ since
$G_B(r)=o(r^s)$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:sub} and the assertion about nonnegative gains]
By Proposition~\ref{prop:near} and \eqref{eq:tilt} there is a
$d>0$ such that
\[
        \sum_{n\ge1}\sum_{A\in\RR_n}2^{-\theta S}e^{d X_n}<\infty .
\]
Use the completed cylinders of diameter $2^{-(S+1)}$. Any
subfamily on which the individual cost is at most the
corresponding summand covers a limsup set of measure zero,
by taking all levels beyond a cutoff. For $\theta$-dimensional
measure we may take every $X_n\ge0$. For $g_{a,b}$ use those
with $dX_n\ge a((S+1)\log2)^b$. On each path in $\KK_c^+$
this holds eventually by \eqref{eq:gain} and $S+1\le3n$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:third}]
Set $d=\sigma^2/32$, $t=p/2$ and
\[
             a_0=\min\{1/16,\ (\log3)\min(\eps,t)d/8\},
\]
with $\eps$ from Theorem~\ref{thm:moment}.
First cover the paths for which
\begin{equation}\label{eq:spike}
         |L_{S_n}|\ge(d/8)((S_n+1)\log2)^{1/3}
\end{equation}
infinitely often. Each corresponding completed cylinder costs at
most the summand in \eqref{eq:moment}, since $D_S\ge-L_S$.
The sum over $n$ converges.

For a path with only finitely many such deviations we claim
that for all large integers $m$,
\begin{equation}\label{eq:tube}
                   |L_j|\le dm\qquad (3m^3\le j\le4m^3).
\end{equation}
Indeed $S_{m^3}<3m^3$ and $S_{4m^3}\ge4m^3$. Bracket $j$
between $S_i$ and $S_{i+1}$ with $m^3\le i<i+1\le4m^3$.
Since the number of ones changes by one between these times,
\[
                 L_{S_{i+1}}-1\le L_j\le L_{S_i}+1.
\]
Both endpoint levels have absolute value at most $3dm/8$
by failure of \eqref{eq:spike} and $S_{i+1}+1\le12m^3$.
This proves the claim.

Under $\mathbf P_\pi$, condition \eqref{eq:tube} has probability
at most $2^{-m}$ for large $m$. Indeed in each of $m$ disjoint
blocks of length $m^2$ starting at $3m^3$ the displacement
must have absolute value at most $2dm$. By \eqref{eq:walk}
the probability in each block is at most
\[
            \frac{4dm+2}{\sigma^2\sqrt{m^2+1}}<\frac12.
\]
For each $4m^3$-bit cylinder satisfying \eqref{eq:tube}, its
$g_{a,1/3}$-cost divided by its $\mathbf P_\pi$-probability
is at most $\exp((3a+\tau d)m)$ by \eqref{eq:tilt}.
Here $3a+\tau d\le(\log2)/2$, since $a\le1/16$,
$\tau<1$ and $d\le1/32$. Thus the total cost at $m$ is at
most $2^{-m/2}$. Summing over $m$ proves the second null cover
and completes the proof.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:paths}]
The infinite-measure bound and \eqref{eq:sub} give the two
claims for $\KK_c^+$. For $\KK$ the lower bound follows by
inclusion. The null assertion follows from \eqref{eq:third},
or directly by covering at depth $n$ with total $\theta$-cost
$2^{-\theta}Z_n(\theta)=O(u_n)$. The statements about integer
paths were proved in Section~\ref{sec:limit}.
\end{proof}

\subsection{Linear and logarithmic thresholds}

We can separate the two signs of the gain more precisely.
For $\delta\ge0$ define
\begin{align*}
 E_\delta&=\left\{x\in\KK:
     X_n\ge-\delta n-\frac{\log(n+1)}{2p}
                   \ \text{infinitely often}\right\},\\
 E_*&=\{x\in\KK:\limsup_{n\to\infty}X_n/n\ge0\}.
\end{align*}

\begin{proposition}[Gain thresholds]\label{prop:gain}
For every $\delta\ge0$,
\[
 \HH^{\,\theta+p\delta/(\log3+\delta)}(E_\delta)=0,\qquad
               \dim_H E_0=\dim_H E_*=\theta.
\]
For each fixed $\delta>0$, each of the two sets
\[
 \{x\in\KK:X_n\ge\delta n\text{ infinitely often}\},
 \qquad
 \{x\in\KK:X_n\le-\delta n\text{ infinitely often}\}
\]
has dimension strictly less than $\theta$. Only the bound for the
second set uses Section~\ref{sec:grid}.
\end{proposition}

\begin{proof}
Choose $0<t<p$ so that Proposition~\ref{prop:near} applies at
$\theta+t$. By \eqref{eq:tilt},
\[
 \sum_{n\ge1}(n+1)^{t/(2p)}\sum_{A\in\RR_n}
             2^{-\theta S}e^{tX_n}
       \ll_t\sum_{n\ge1}(n+1)^{-3/2+t/(2p)}<\infty .
\]
Put $L=\log(n+1)/(2p)$. At a level in the definition of
$E_\delta$, use $S\log2=n\log3-X_n$ to obtain
\[
       X_n+L+\frac{\delta}{\log3+\delta}S\log2
       =\frac{\log3}{\log3+\delta}(X_n+\delta n+L)
          +\frac{\delta L}{\log3+\delta}\ge0 .
\]
Writing $d=\delta/(\log3+\delta)$, we have
$2^{-pdS}\le2^{-tdS}\le \exp(t(X_n+L))$ since $p>t$.
Thus the completed cylinder at exponent $\theta+pd$ costs
at most its summand. The tail cover gives the
null assertion. Now $E_*\subset E_\delta$ for every $\delta>0$.
Let $\delta\downarrow0$ for the dimension upper bound. Both
$E_0$ and $E_*$ contain $\KK_c^+$ for the $c$ of
Proposition~\ref{prop:path}, giving the lower bounds.

For the positive deviation, use the same sum without the
polynomial factor. Choose $0<\xi<\theta$ with
$3\xi\log2\le t\delta$. On the indicated levels,
$\xi S\log2\le tX_n$, so the $(\theta-\xi)$-costs are summable.
For the negative deviation use Theorem~\ref{thm:partition} at
$\theta-\eps_0$. The corresponding exponential is
$e^{-\eps_0 X_n}$ and it suffices to take
$3\xi\log2\le\eps_0\delta$.
\end{proof}

The dimension drop here is for each fixed $\delta$. There is
no uniform gap asserted as $\delta\downarrow0$. In particular,
for the dimension upper bound on $\KK$, only paths with
$\limsup X_n/n<0$ remain after the estimate on $E_*$.
Critical nullity for $E_0$ alone would leave a larger set of
paths to be covered. The estimates on the two gauges
for $\KK$ leave the exact Hausdorff gauge open.

\subsection{An exact dimension for each nonnegative gain}

For $\pi\le q\le1$ put
\[
    v(q)=\log3-\frac{\log2}{q},\qquad
    \mathfrak h(q)=-q\lgd q-(1-q)\lgd(1-q),
\]
with $0\lgd0=0$. The rates $v(q)$ run from zero to $\log(3/2)$.
For $v\in\R$ and $c\ge0$ define
\begin{align*}
 \mathcal F(v,c)&=\{x\in\KK:X_n/n\to v,\ \text{every advantage is at least }c\},\\
 \mathcal U(v)&=\{x\in\KK:\limsup_{n\to\infty}X_n/n\ge v\},\\
 \mathcal G(v)&=\{x\in\KK:X_n\ge vn\text{ infinitely often}\}.
\end{align*}

\begin{proposition}[Nonnegative gain levels]\label{prop:levels}
For every $\pi\le q\le1$, with $v=v(q)$, there exists $c>0$
such that $\mathcal F(v,c)$ is nonempty and
\[
  \dim_H \mathcal F(v,c)=\dim_H \mathcal F(v,0)=\dim_H \mathcal U(v)
      =\dim_H \mathcal G(v)=\mathfrak h(q).
\]
At the upper endpoint $\mathcal G(\log(3/2))=\{-1\}$ in $\Z_2$.
For $v>\log(3/2)$ the set $\mathcal G(v)$ is empty.
These assertions are independent of the integer calculation.
\end{proposition}

\begin{proof}
First take $\pi<q<1$. Put $\tau_q=\log(q/(1-q))>0$.
For a string $w$ of length $m$ with $N_m$ ones we have
\begin{equation}\label{eq:biasmass}
 \log\mathbf P_q([w])=-\mathfrak h(q)m\log2+\tau_q(N_m-qm).
\end{equation}
Fix $s>\mathfrak h(q)$ and put $d=(s-\mathfrak h(q))\log2/2$.
For $x\in \mathcal U(v)$ there are infinitely many $n$ with
\[
       X_n/n\ge v-d\log2/(\tau_q q).
\]
At $m=S_n$ we have $N_m=n\le m$ and
$q(X_n-vn)=(n-qm)\log2$. Hence $\tau_q(N_m-qm)\ge-dm$.
The first $m$ bits give a cylinder satisfying
$2^{-sm}\le e^{-dm}\mathbf P_q([w])$.
We can omit the next forced bit in this cover.
At each $m$ the total $s$-cost of all such cylinders is at most
$e^{-dm}$. Taking tails proves $\HH^s(\mathcal U(v))=0$.

For the reverse inequality, condition $\mathbf P_q$ on survival
at all depths with advantage at least $c=c_q$. That event
has positive probability by \eqref{eq:coin} and
Theorem~\ref{thm:survival}. The strong law $N_m/m\to q$
continues to hold almost surely under the conditional measure.
Taking $m=S_n$ shows $S_n/n\to1/q$, hence $X_n/n\to v$.
By \eqref{eq:biasmass}, for every $0<s<\mathfrak h(q)$ the
conditional mass of an $m$-bit cylinder is $o(2^{-sm})$ along
almost every such path. Indeed conditioning increases the mass
by at most a fixed factor. The mass argument used in the proof
of Theorem~\ref{thm:fine} gives $\HH^s(\mathcal F(v,c))=\infty$.
Now $\mathcal F(v,c)\subseteq \mathcal F(v,0)\subseteq \mathcal U(v)$.

At $q=\pi$ use $\KK_c^+\subseteq \mathcal F(0,c)$ and
$\mathcal U(0)=E_*$. At $q=1$, continuity of $\mathfrak h$ and the
upper bounds for $q<1$ give $\dim_H \mathcal U(v(1))=0$.
The path of all ones has intercept $(3/2)^n-1$ at depth $n$.
This attains the universal upper bound, and the prefix bound
at depth $n-1$ gives advantage at least $1/3$, hence exactly
$1/3$ by Lemma~\ref{lem:finite}. This path belongs to
$\mathcal F(v(1),1/3)$.

Finally $\mathcal G(v)\subseteq \mathcal U(v)$, and $\mathcal F(v',0)\subseteq \mathcal G(v)$
whenever $v'>v$. For $q<1$ let $v'=v(q')$ with $q'\downarrow q$.
Continuity gives the required lower bound. At $q=1$ equality $X_n=nv(1)$ requires $S_n=n$, hence
all the first $n$ gaps are one. This occurs infinitely often
only on the all-ones path, which is $-1$ in $\Z_2$ since
$2^{n+1}-1$ realizes its first $n$ gaps. Since $S_n\ge n$,
no rate larger than $\log(3/2)$ occurs.
\end{proof}

\subsection{An inverse-gain series and ordinary orbits}

With $X_0=0$ put
\[
     E_{\rm sum}=\left\{x\in\KK:
                        \sum_{j\ge0}\exp(-X_j)<\infty\right\}.
\]
For a positive odd integer, call its $U$-orbit escaping if all
its terms are distinct. This is equivalent to tending to infinity.

\begin{proposition}[Ordinary integer paths]\label{prop:ordinary}
We have
\[
 E_{\rm sum}\subseteq E_0\subseteq E_*,\qquad
 \dim_H E_{\rm sum}=\theta,\qquad \HH^\theta(E_{\rm sum})=0 .
\]
On the positive odd integers the three sets agree. They pick out
exactly the starts in $\KK$ whose orbits escape. There exists
an escaping orbit if and only if $E_{\rm sum}$ contains a
positive integer. There exists a $U$-cycle in $\OO$ other than $\{1\}$
if and only if $\KK\setminus E_*$ contains an integer $x>1$.

On the path of $1$ we have $X_n=n\log(3/4)$. For every other
$x\in\KK\cap\OO$,
\[
             \liminf_{n\to\infty} X_n/n\ge\log(9/10).
\]
In particular no positive integer belongs to the lowest
liminf level of Theorem~\ref{thm:slow}.
\end{proposition}

\begin{proof}
Convergence implies $X_j\to+\infty$. The allowance in the
definition of $E_0$ is $o(n)$, giving the two inclusions.
Every path in $\KK_c^+$ has $X_j\ge 2\log j$ eventually.
Thus $E_{\rm sum}$ contains a set of dimension $\theta$ by
Theorem~\ref{thm:paths}, and Proposition~\ref{prop:gain}
gives the upper bound and nullity.

For $x\in\OO$ let $y_j=U^jx$ and write
\[
 Q_n(x)=\sum_{0\le j<n}\log\left(1+\frac1{3y_j}\right).
\]
For $x\in\KK\cap\OO$, taking logarithms of the odd steps
and telescoping gives
\[
 X_n=\log y_n-\log x-Q_n(x),\qquad
 \sum_{0\le j<n}e^{-X_j}=3x\big(e^{Q_n(x)}-1\big).
\]
Indeed, $e^{Q_{j+1}}-e^{Q_j}=e^{Q_j}/(3y_j)=e^{-X_j}/(3x)$.
The energy bound for paths without repetitions in
\cite[Lemma 4.1]{component} gives
$Q_\infty(x)=\lim_n Q_n(x)<\infty$ on an escaping
orbit. Hence $x\in E_{\rm sum}$. Otherwise $y_{m+r}=y_m$ for
some $r>0$. For $n\ge m$ we have $X_{n+r}=X_n-Q_r(y_m)$,
so $X_n/n\to-Q_r(y_m)/r<0$ and $x\notin E_*$.

By \cite[Proposition 5.2]{component} each component contains a start that wins
at every depth. Orbits in the same component meet, so escape
and the eventual cycle are preserved on passing to this start.
A permanent winner reaching $1$ is itself $1$, since $1$
wins at its own endpoint at every depth and the winning
history is unique. This proves both existence tests.

For $1$ all gaps are two. Every other permanent integer
winner has $y_j\ge3$ for all $j$. Hence $Q_n(x)\le n\log(10/9)$,
giving the stated bound. Finally $v_-<\log(3/4)<\log(9/10)$.
\end{proof}

The existence test for escape concerns $E_{\rm sum}$. It does
not assert that an escaping component would have an integer
representative in $\KK_c^+$.

\section{The lowest rate of gain}\label{sec:slow}

The bound $X_n>nv_-$ follows at once from Lemma~\ref{lem:clock}.
We first show that its integer rounding is attained at every
depth. We then use rigidity in the equality case to bound the
size of the set of paths approaching this rate.

\subsection{A longest record at each depth}

The block $W=(2,1,2,4)$ acts by $z\mapsto(81z+119)/512$.
Its fixed point is $119/431$. A preceding gap two gives the
starting point $15/431$. This suggests completing as many copies
of $W$ as possible and taking gaps two in the last incomplete
block. The superscripts in the next display denote repetition.

\begin{proposition}[Exact durations and denominators]\label{prop:duration}
Write $n=4q+1+r$ with $q\ge0$ and $0\le r\le3$. Then
\[
 A_{q,r}=(2)\,W^q(2)^r\in\RR_n,\qquad
 S(A_{q,r})=\ell_n=\floor{(9n-1)/4},\qquad
 g(A_{q,r})=\begin{cases}1/3&n\le4,\\5/27&n\ge5.\end{cases}
\]
For every $n\ge1$ the least integer $m\ge0$ making
$2^mH_n(y)$ integral for all odd endpoints $y$ is $\ell_n$.
\end{proposition}

\begin{proof}
Consider the map on positive integers
\[
 D(b)=\begin{cases}
       b/2 & b\text{ even},\\
       (3b+431)/2 & b\text{ odd}.
       \end{cases}
\]
Say $b$ reaches $119$ if $D^s b=119$ for some $s\ge0$.
Among the $131$ numbers $1,4,\ldots,391$ only $238$ reaches
$119$. Here is a complete test. For each of the other numbers
the last loop returns to its starting value within $59$ steps.
\begin{verbatim}
def D(b):
    return b // 2 if b % 2 == 0 else (3*b + 431) // 2

assert D(238) == 119
for t in range(1, 394, 3):
    if t == 238: continue
    x = t
    for j in range(61):
        assert x != 119
        x = D(x)
    z = x
    for j in range(59):
        assert x != 119
        x = D(x)
        if x == z: break
    assert x == z
\end{verbatim}
Thus a positive odd $b$ reaching $119$ is $15$ or at least
$119$. Indeed, if $b\ne119$ then $D(b)\equiv1\bmod3$, so
$D(b)=238$ or $D(b)\ge394$. Also $D^s15=119$ exactly for
$s\equiv2\bmod9$. The first two steps lead to $238$ and $119$,
and we have the cycle
\[
   119,\ 394,\ 197,\ 511,\ 982,\ 491,\ 952,\ 476,\ 238,\ 119 .
\]

\smallskip
\noindent\emph{Terminal residues.}
Set $G_j^*=3^j2^{-\ell_j}$ and let $y$ be any odd endpoint
of $A_{q,r}$. The duration is $\ell_n=9q+2+2r$.
Write $w_r=m_r/2^{i_r}$ with the following data.
\[
 \begin{array}{c|rrrr}
     r&0&1&2&3\\\hline
     m_r&119&197&511&2395\\
     i_r&0&0&1&3\\
     t_r&0&7&5&3
 \end{array}
 \qquad
 D^{i_r+t_r}m_r=119,\qquad \ell_n+t_r\equiv2\bmod9 .
\]
For the first identity the extra entry $2395$ goes to $3808$
and then to $1904,952,476,238,119$. Applying the affine word to
$15/431$ gives $w_r/431$ since $4w_{j+1}=3w_j+431$ for $j<3$.
This is a rational substitution. For $r=2,3$ the trailing twos
are not the actual next gaps of $15/431$. Thus
\begin{equation}\label{eq:root}
        431h(A_{q,r})+15G_n^*=w_r,\qquad
        431y\equiv w_r\bmod 3^n ,
\end{equation}
where two is inverted modulo powers of three. The congruence
follows by subtracting the two affine identities.

\smallskip
\noindent\emph{Lifting the competitors.}
For every history of $k\le n$ steps to $y$, with duration $s$
and intercept $h$, there is an integer $b$ such that
\begin{equation}\label{eq:project}
 431h+3^k2^{-s}b\le w_r,\qquad
 b\ge119\quad\text{or}\quad
 (b=15,\ s+t_r\equiv2\bmod9).
\end{equation}
We give the details since positivity under inversion matters.

First suppose the terminal numerator is an odd integer $m$
with $D^t m=119$ and $431y\equiv m\bmod3^k$.
At a reverse step $2^a y'=3x'+1$ with
$431y'\equiv m'\bmod3^{j+1}$, suppose that $m'$ reaches $119$.
Then $z=2^{a-1}m'$ reaches $119$ by first halving $a-1$ times,
and $2z\equiv431\bmod3$, so $z\equiv1\bmod3$. The finite
test gives $z\ge238$. Hence $b'=(2z-431)/3$ is positive and
odd, $D^a b'=m'$, and $431x'\equiv b'\bmod3^j$. Continue
with $b'$. Composing yields $431h+3^k2^{-s}b=m$ with $b$ odd
and $D^{s+t}b=119$. This proves \eqref{eq:project} for $r=0,1$.

For $r=2,3$ the empty history permits $b=119$. In any nonempty
history the last exponent $a$ is even, since $y\equiv1\bmod3$.
If $a>i_r$, put $z=2^{a-i_r-1}m_r$. For the last step
$2^a y=3x'+1$ we have
\[
         2z=2^a w_r\equiv431(3x'+1)\pmod{3^k}.
\]
Again $z$ reaches $119$ and $z\equiv1\bmod3$. Hence $b'=(2z-431)/3$
is positive and odd, $431x'\equiv b'\bmod3^{k-1}$, and $b'$
reaches $119$ in $a-i_r+(i_r+t_r)=a+t_r$ steps. Continue with
the integer case.
The only remaining case is $r=3$, $a=2$. This takes us back
to $w_2$ with one less power of three, since
$4w_3=3w_2+431$ and $t_2=2+t_3$. Apply the preceding case
there and compose with the last step. This proves
\eqref{eq:project} in full.

\smallskip
\noindent\emph{Comparison.}
For each of $H_n(y)$ and $H_{n-1}(y)$ use a shortest attaining
history, so $s\le\ell_k$ by Lemma~\ref{lem:clock}, also when
$k=0$. Since $G_{j+1}^*\le(3/4)G_j^*$, we have
$3^k2^{-s}b\ge15G_n^*$. Thus \eqref{eq:root}
attains the maximum at $n$.

Suppose now $k<n$. For $b\ge119$ the lower bound improves to
$119(4/3)G_n^*=(15+431/3)G_n^*$. If $b=15$ the time congruence
forces $s\le\ell_n-9$. In particular $n\ge5$. For $k\le n-4$
use $G_k^*\ge G_{n-4}^*=(512/81)G_n^*$. For $k>n-4$ use
$3^k\ge3^{n-4}$ and $2^{-s}\ge512\cdot2^{-\ell_n}$.
In both cases
\[
       3^k2^{-s}b\ge15(512/81)G_n^*
                      =(15+431\cdot5/27)G_n^* .
\]
This gives the claimed lower bounds for the advantage.
For $n\le4$ use Lemma~\ref{lem:finite} for the reverse bound.
For $n\ge5$ the earlier word $A_{q-1,r}$ is available at $y$,
since \eqref{eq:root} has the same $w_r$ modulo $3^{n-4}$.
It gives exactly the last bound. This proves the advantage formula.

Finally the first attaining word for any table value has
duration at most $\ell_n$. The numerator $2^S h$ for a nonempty
word is odd by \eqref{eq:affine}. Applying this to $A_{q,r}$
proves minimality of the denominator.
\end{proof}

The infinite word $(2)W^\infty$ gives the point $15/431$
in $\Z_2$. Indeed on numerators with denominator $431$ the
successive odd steps are
\[
    15\xrightarrow{2}119\xrightarrow{2}197
       \xrightarrow{1}511\xrightarrow{2}491\xrightarrow{4}119,
       \qquad 2^a z'=3z+431\quad(z\xrightarrow{a}z').
\]
The odd target forces each exponent to be exact. Equivalently
a positive integer $x$ with $431x\equiv15\bmod2^{S+1}$ realizes
the indicated prefix of duration $S$. Each step consumes
exactly $a$ powers of two in this congruence. Thus the prefixes
at $4q+1$ are records, and inheritance gives records at every
depth. Monotonicity of advantage gives the bounds in
Theorem~\ref{thm:slow}. The successive durations at depths
$4q+1,\ldots,4q+4$ are $9q+(2,4,5,7)$, respectively. Hence
$X_n/n\to v_-$ and $15/431\in\mathcal F(v_-,5/27)$. This also
proves the criterion for $X_n\le-bn$ infinitely often.
The point is outside $\N$.

\subsection{Rigidity and dimension}

We quantify the loss in duration caused by deviations from $W$.
For $A\in\RR_n$ put $\Delta(A)=9n-4S(A)$.

\begin{proposition}[Near-maximal durations]\label{prop:rigid}
At depth $4q+1$ only $A_{q,0}$ has duration $9q+2$. The only
point in $\KK$ attaining this bound for infinitely many $q$ is
$15/431$. For every $0<z<1$ there exists $0<w<1$ such that
\[
       \sum_{n\ge1}\ \sum_{A\in\RR_n}z^{S(A)}w^{\Delta(A)}<\infty .
\]
For every $s>0$ there is a $\delta>0$ with $v_-+\delta<0$ and
\[
  \HH^s\{x\in\KK:X_n\le(v_-+\delta)n
                       \text{ infinitely often}\}=0 .
\]
\end{proposition}

\begin{proof}
Call the four columns in the proof of Lemma~\ref{lem:clock}
phases $1,2,3,4$ in that order. A phase is an induction state.
After a restart it need not coincide with the depth modulo four.
We may start at any positive
depth $j$ in phase one with an integer bound $B$ for $S_j$,
provided the phase-one inequalities hold with $e=B-S_j$,
$c=2^{-e}h_j$. The proof of that lemma uses only the current
phase and increases the bound successively by $2,2,2,3$.
In particular at $j+k$ we have $4S_{j+k}\le4B+9k$.
Use subscripts $1,2,3,4,5$ for the states from $j$ to $j+4$,
so state $5$ is in phase one again. Write $a_i$ for the gap
from state $i$ to state $i+1$.

We first record two backward implications.
\begin{align}
 c_3\ge1/2 &\ \Longrightarrow\ e_2=0,\ c_2\ge1/3,
        \label{eq:back3}\\
 e_2=0,\ c_2\ge1/3 &\ \Longrightarrow\ e_1=0,\ a_1=2 .
        \label{eq:back2}
\end{align}
Indeed $4c_3=3c_2+2^{-e_2}$ and $c_2<1/2$ give
\eqref{eq:back3}. In \eqref{eq:back2} we have $a_1=2+e_1$.
The case $e_1\ge3$ gives $4c_2<6/5+1/8<4/3$, and $e_1=1$
would force $c_2\ge1/2$. If $e_1=2$ and $y_1\equiv2\bmod3$,
then $c_2\ge7/16$ by the two-step comparison, yet
$4c_2<6/5+1/4$. If $e_1=2$ and $y_1\not\equiv2\bmod3$,
the first refinement in Lemma~\ref{lem:clock} gives
$4c_2<1+1/4$. This proves \eqref{eq:back2}.

Suppose $e_5=0$. Then $a_4=3+e_4$ is even since $c_5<2/5$.
If $e_4\ge3$ then $e_3\ge2$ since $a_3\ge1$. Consequently
$4c_4<15/8+1/4$ and $8c_5=3c_4+2^{-e_4}<2$, impossible.
Hence $e_4=1$, $a_4=4$, $c_4\ge1/2$. Also
$y_4\not\equiv2\bmod3$ since otherwise $c_5\ge7/16$.
Thus $a_3=1+e_3$ is even. The case $e_3\ge3$ gives
$4c_4<15/8+1/8=2$, so $e_3=1$, $a_3=2$ and $c_3\ge1/2$.
Applying \eqref{eq:back3} and \eqref{eq:back2} gives
$a_2=1$ and
\begin{equation}\label{eq:rigid}
          e_5=0\ \Longrightarrow\ e_1=0,\quad
                    (a_1,a_2,a_3,a_4)=W .
\end{equation}
Starting at $j=1$, $B=2$, repeat this argument backwards to
prove uniqueness at depth $4q+1$. Equality at infinitely many
such depths therefore determines the entire path.

A second implication permits a change of phase. If
$c_5\ge23/64$ then $3c_4+2^{-e_4}\ge23/8$ and $c_4<23/32$
give $e_4=0$ and $c_4\ge5/8$. Now
$3c_3+2^{-e_3}\ge5/2$ forces $c_3\ge1/2$. Thus $e_1=0$ by
\eqref{eq:back3} and \eqref{eq:back2}. It follows that
if $e_1>0$ then $e_5>0$ and $c_5<23/64$. We may lower the
bound at state $5$ by one and restart in phase four. This
doubles $c_5$ and leaves it strictly below $23/32$.

Parse a record after its first gap, starting with $B=2$.
While at least nine gaps remain, read $W$ if it occurs and
increase $B$ by nine. Otherwise read nine gaps. In the latter
case \eqref{eq:rigid} gives a positive deficit after four gaps.
Use the change of phase over the next four, then advance once
more to phase one. The new bound is $B+9+8+3=B+20$. Thus
$9j-4B$ increases by one per nine-gap group and stays fixed on
$W$. It begins at one. By the duration bound for the remaining
at most eight gaps, the number $d$ of nine-gap groups satisfies
$\Delta(A)\ge9j-4B=1+d$, where $j$ is the depth before
the final fragment.

Choose $z<z'<1$. With $C=1+(1-z')^{-1}$, the sum of
$(z')^S$ over strings of at most $k$ arbitrary gaps is at most
$C^k$ for $k\ge1$, by allowing an empty choice in each position.
Choose $0<w<1$ so small that $(z')^9+wC^9<1$.
A block $W$ costs $(z')^9$, and all nine-gap groups together
cost at most $wC^9$ when marked with one factor $w$.
Including the first gap and the final fragment gives, at any
depth,
\[
      \sum_{A\in\RR_n}(z')^{S(A)} w^{\Delta(A)}
             \le \frac{C^9}{1-(z')^9-wC^9}.
\]
Each description determines its word. Replacing $z'$ by $z$
multiplies each term by at most $(z/z')^n$, as required.

Finally set $z=2^{-s/2}$ and take $w$ as above.
Choose $0<\delta<-v_-$ with
$4\delta\log(1/w)\le(s/2)(\log2)^2$. When
$X_n\le(v_-+\delta)n$, we have $\Delta(A)\log2\le4\delta n$.
Thus the completed cylinder has $s$-cost at most
$2^{-sS(A)}\le z^{S(A)}w^{\Delta(A)}$. Summing over all
sufficiently late levels gives null measure.
\end{proof}

For each $s>0$ choose $\delta$ as in Proposition~\ref{prop:rigid}.
Every path with $\liminf X_n/n=v_-$ satisfies
$X_n\le(v_-+\delta)n$ infinitely often, so the set of such
paths has zero $\HH^s$-measure. Letting $s\downarrow0$ proves
the dimension assertion of Theorem~\ref{thm:slow}. The
argument gives no dimension formula
for the interior of the negative range.

\section*{Formal verification and reproducibility}

The accompanying Lean~4 development gives proofs of all 33
numbered results. The index \texttt{verification.md} identifies
the declarations for each result and specifies which conclusions
use the finite certificate or the two Diophantine theorems.
Of the 33 results, 21 use none of these inputs. In seven more,
only part of the result requires the certificate. Four use the
certificate alone, and Corollary~\ref{cor:loss} uses all three.

The development uses Mathlib~v4.36.0 and source modules from
\cite{D,B,digits,component}. It represents each record by its
least start, finite probabilities by sums on bit strings, and
infinite paths by a product space with an isometry to the
$2$-adic integers. The index gives the normalization conventions.

For the calculation in Section~\ref{sec:grid} the Lean input
\texttt{Grid.Certificate} asserts the existence of a bounded
table of natural numbers satisfying \eqref{eq:gap} and
\eqref{eq:cap}.
The recurrence for $b_j$, the rounded coefficients, the ranges
and both tests are part of the definition. The passage from
those comparisons to the one-bit inequality, the renewal
estimate and Theorem~\ref{thm:moment} is proved in Lean. The
formal specification of the byte stream is proved equivalent to
the two comparisons. This includes the indexing, the cancellation
of the common divisor in the height test and the integer limit
used for each row of \eqref{eq:cap}. Lean also checks exactness at every
binary scale from $2^{29}$ upwards through depth thirteen, the inverse
residue enumeration, the cutoff in the reverse traversal and
bounds on both weighted sums. For Section~\ref{sec:packed} it
proves the pairing and two-cell rules, the rounding implication
and the indexing and decoding of the packed integer, including
the sequential reading rule. The quotient and remainder form
of \eqref{eq:cap} used by the independent readers is proved
equivalent to the original test. Either table suffices.
For the header of the direct checker, \texttt{packet.py} generates proofs of all
$23\,177$ entries in $232$ blocks. Lean checks them by kernel
reduction, including the comparisons of adjacent powers for
rounding. The table itself is generated and checked outside Lean.
An additional checker indexes unit residues by powers of two
and verifies the same witness. Direct enumeration and a separate
search over odd starts reproduce the small example in
Section~\ref{sec:count}.

Several smaller checks are independent of the large table.
Lean verifies the piecewise linear comparison in
Proposition~\ref{prop:scalar} on the full real interval and
proves the four residue bounds at every depth. Kernel reduction
verifies the $131$ tests in Section~\ref{sec:slow} and the
example showing that $2^{29}$ is necessary. The latter uses a
recursive upper bound for a single endpoint.

For Corollary~\ref{cor:loss}, the proof of the loss bound
in \cite[Proposition~10.2]{digits} uses two further inputs
from \cite{B}.
They are \texttt{Schlickewei23}, the two-dimensional
specialization at the real, $2$-adic and $3$-adic places
of \cite[Theorem 2.3]{bilu}, and \texttt{BLS}, the logarithmic
lower bound of \cite[Theorem 1]{bls}. Both are explicit
parameters. Neither is used for the counts, the critical
moment, the survival laws or the Hausdorff measures.
The build instructions distinguish checking the axioms of
proof terms from inspecting the mathematical premises of
their statements.

\section*{Use of artificial intelligence}

Yakun Wang initiated and directed this project and provided
feedback throughout. Inspired by the constructions of the
hyperreal and surreal numbers, he proposed retaining information
about the arithmetic history of an integer under Collatz
iteration. He also proposed studying energy through collections
of trajectories and constructing competing histories by
redistributing divisions by two while preserving the endpoint.
The present paper grew out of the study of which starting
integers appear in these comparisons and which histories
continue to win at every depth.

The mathematical framework of this paper and several of its
main results emerged through iterative discussions between
the author and OpenAI's GPT-6.2 and GPT-6.3 models. The models
substantially developed the initial ideas and carried out much
of the subsequent work, including constructing, drafting, and
reviewing the mathematical proofs, formalizing the results in
Lean, preparing and checking the finite computations, and
revising the manuscript.

Lean proofs have been completed for all numbered mathematical
results in this paper, with the finite arithmetic certificate
and the two external Diophantine theorems specified above taken
as explicit inputs where needed. The author has not independently
checked every step of the informal proofs.

\end{document}